\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Differential transfer and Sun's twenty-one primed trinomial series},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}

\newcommand{\K}{\mathcal K}
\newcommand{\G}{\mathcal G}
\newcommand{\E}{\mathcal E}
\newcommand{\LL}{\mathcal L}
\newcommand{\Dl}{\Delta}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\vect}[1]{\boldsymbol{#1}}
\newcommand{\ah}{\hat\alpha}
\newcommand{\bh}{\hat\beta}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\Res}{\operatorname{Res}}
\allowdisplaybreaks[1]
\title[Differential transfer for primed trinomial series]{Differential transfer and Sun's twenty-one primed trinomial series}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
The generating function with coefficients $\binom{2n}{n}^{2}T_{2n}(b,c)$ and the one obtained on dividing these coefficients by $(n+1)(2n-1)$ satisfy explicit differential equations of order four, and their companion systems are equivalent over $\Q(\kappa,u)$ by an explicit matrix of determinant $9u^2/(16(1-2\kappa u+u^2)^2)$, where $u=16(b^2-4c)z$ and $\kappa=(b^2+4c)/(b^2-4c)$. Consequently every quadratic weight in the second family equals a cubic weight in the first. Combined with the factorization of Wan and Zudilin into elliptic periods, modular equations of degrees $3,5,7,13,17,19$ and Legendre's relation, this proves the twenty-one identities of Conjecture~3.4 of Z.-W.~Sun, the primed series of type~IV. The same computation evaluates the twenty-one unprimed series (IV1)--(IV21); for these, a proof had been written out for one series and the method indicated for seventeen others. The fifteen series with real moduli occur in pairs exchanged by Landen's transformation, and each evaluation uses the modular data of the paired series. All algebraic steps are exact and are reproduced by a certificate program.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
For integers $b,c$ the generalized central trinomial coefficient is
\begin{equation}\label{eq:T}
T_n(b,c)=[x^n](x^2+bx+c)^n=\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}i b^{n-2i}c^i .
\end{equation}
Z.-W.~Sun \cite{SunList,Sun14} conjectured twenty-one series for $1/\pi$ of ``type IV'', labelled (IV1)--(IV21), with summands $(A+Bn)\binom{2n}n^2T_{2n}(b,c)/m^n$, and later \cite[Conjecture~3.4]{Sun20} twenty-one companions (IV1$'$)--(IV21$'$) with summands
\[
\frac{(an^2+dn+e)\binom{2n}n^2T_{2n}(b,c)}{(n+1)(2n-1)\,m^n}.
\]
The factor $(n+1)(2n-1)$ suggests integrating the trinomial generating function twice. The results below show that the integrations can be eliminated by rational differential operations valid for the whole two-parameter family, before any special value is chosen, and then evaluate all forty-two series.

Throughout, $b$, $c$, $m$ and the weights are those of one row of Tables~\ref{tab:primed} and~\ref{tab:unprimed}; the index $j\in\{1,\dots,21\}$ of the row is attached when several rows are compared. Put
\begin{equation}\label{eq:FH}
f_n=\binom{2n}n^2T_{2n}(b,c),\qquad
F(z)=\sum_{n\ge0}f_nz^n,\qquad
H(z)=\sum_{n\ge0}\frac{f_nz^n}{(n+1)(2n-1)},
\end{equation}
so that $F(0)=1$ and $H(0)=-1$; the term $n=0$ is always included. We use
\begin{equation}\label{eq:coordinates}
\delta=b^2-4c\ne0,\quad u=16\delta z,\quad
\kappa=\frac{b^2+4c}{\delta},\quad
\Dl=1-2\kappa u+u^2,\quad \theta=u\frac{\dd}{\dd u}=z\frac{\dd}{\dd z}.
\end{equation}
When $u$ is the independent variable, $F$ and $H$ denote the functions \eqref{eq:FH} composed with $z=u/(16\delta)$; they depend on $(b,c)$ only through $\kappa$ (Section~\ref{s:ops}).

\subsection{Statements}
The first theorem concerns the two families of generating functions; the remaining four concern the special values.

\begin{theorem}[Rational differential transfer]\label{thm:main-transfer}
The functions $F$ and $H$ are annihilated by the operators $\LL_F$ and $\LL_H$ of order four given in \eqref{eq:PF} and \eqref{eq:PH}. Their companion systems are equivalent over $\Q(\kappa,u)$: for
\[
\vect F=(F,\theta F,\theta^2F,\theta^3F)^{t},\qquad
\vect H=(H,\theta H,\theta^2H,\theta^3H)^{t},
\]
the matrix $G$ defined in \eqref{eq:Grow} satisfies
\begin{equation}\label{eq:main-gauge}
\boxed{\ \vect F=G\vect H,\qquad
\det G=\frac{9u^2}{16\Dl^2},\qquad
\theta G+GM_H-M_FG=0,\ }
\end{equation}
where $M_F$ and $M_H$ are the companion matrices of $\LL_F$ and $\LL_H$. At every point with $u(1-u)\Dl\ne0$, each expression $a\theta^2H+d\theta H+eH$ is a linear combination of $F,\theta F,\theta^2F,\theta^3F$ with coefficients in $\Q(\kappa,u)$, given explicitly in \eqref{eq:cubic-rule}.
\end{theorem}

\begin{theorem}\label{thm:four}
The four series below converge absolutely, and
\begin{align}
\sum_{n\ge0}\frac{(356n^2+288n+7)\binom{2n}n^2T_{2n}(7,1)}
 {(n+1)(2n-1)(-2304)^n}&=-\frac{304}{3\pi},\label{eq:IV1}\\
\sum_{n\ge0}\frac{(34n^2+45n+5)\binom{2n}n^2T_{2n}(10,1)}
 {(n+1)(2n-1)\,9216^n}&=-\frac{20\sqrt2}{3\pi},\label{eq:IV4}\\
\sum_{n\ge0}\frac{(148n^2+272n+43)\binom{2n}n^2T_{2n}(10,-2)}
 {(n+1)(2n-1)\,4608^n}&=-\frac{28\sqrt6}{\pi},\label{eq:IV19}\\
\sum_{n\ge0}\frac{(3332n^2+17056n+3599)\binom{2n}n^2T_{2n}(238,-14)}
 {(n+1)(2n-1)\,1161216^n}&=-\frac{744\sqrt2}{\pi}.\label{eq:IV20}
\end{align}
These are \textup{(IV1$'$)}, \textup{(IV4$'$)}, \textup{(IV19$'$)} and \textup{(IV20$'$)} of \cite[Conjecture~3.4]{Sun20}.
\end{theorem}
The four series of Theorem~\ref{thm:four} represent the three geometric situations that occur: the point of the period parametrization lies on the unit circle for \eqref{eq:IV1}, in the unit square for \eqref{eq:IV4}, and has one coordinate larger than $1$ for \eqref{eq:IV19} and \eqref{eq:IV20}.

\begin{theorem}[The primed series]\label{thm:all}
For each of the twenty-one rows of Table~\ref{tab:primed},
\[
S'_j=\sum_{n\ge0}\frac{(a_jn^2+d_jn+e_j)\binom{2n}n^2T_{2n}(b_j,c_j)}
 {(n+1)(2n-1)\,m_j^n}=\frac{C'_j}{\pi},
\]
with absolute convergence. Thus all twenty-one identities of \cite[Conjecture~3.4]{Sun20} hold.
\end{theorem}
\begin{table}[ht]
\centering\small
\caption{The primed series: $S'_j=C'_j/\pi$.}\label{tab:primed}
\begin{tabular}{@{}rrrrrrrl@{}}\toprule
$j$ & $b_j$ & $c_j$ & $m_j$ & $a_j$ & $d_j$ & $e_j$ & $C'_j$\\\midrule
1 & $7$ & $1$ & $-2304$ & $356$ & $288$ & $7$ & $-304/3$\\
2 & $62$ & $1$ & $-230400$ & $172$ & $141$ & $-1$ & $-80/3$\\
3 & $322$ & $1$ & $-33177600$ & $782$ & $771$ & $19$ & $-90$\\
4 & $10$ & $1$ & $9216$ & $34$ & $45$ & $5$ & $-20\sqrt{2}/3$\\
5 & $38$ & $1$ & $57600$ & $106$ & $193$ & $27$ & $-10\sqrt{6}$\\
6 & $198$ & $1$ & $1536640000$ & $214166$ & $221463$ & $7227$ & $-9240\sqrt{6}$\\
7 & $18$ & $1$ & $102400$ & $112$ & $126$ & $9$ & $-6\sqrt{15}$\\
8 & $30$ & $1$ & $802816$ & $926$ & $995$ & $55$ & $-60\sqrt{7}$\\
9 & $110$ & $1$ & $331776$ & $1136$ & $2962$ & $503$ & $-90\sqrt{7}$\\
10 & $322$ & $1$ & $5308416$ & $5488$ & $8414$ & $901$ & $-294\sqrt{7}$\\
11 & $198$ & $1$ & $7840000$ & $170$ & $193$ & $11$ & $-6\sqrt{14}$\\
12 & $102$ & $1$ & $108160000$ & $104386$ & $108613$ & $4097$ & $-2040\sqrt{39}$\\
13 & $1298$ & $1$ & $2190240000$ & $7880$ & $8217$ & $259$ & $-144\sqrt{26}$\\
14 & $1298$ & $1$ & $31539456$ & $6152$ & $45391$ & $9989$ & $-663\sqrt{3}$\\
15 & $4898$ & $1$ & $416160000$ & $147178$ & $2018049$ & $471431$ & $-3740\sqrt{51}$\\
16 & $5778$ & $1$ & $834054400$ & $1979224$ & $5771627$ & $991993$ & $-73872\sqrt{10}$\\
17 & $5778$ & $1$ & $192966918400$ & $233656$ & $239993$ & $5827$ & $-4080\sqrt{19}$\\
18 & $54758$ & $1$ & $59224089600$ & $5890798$ & $32372979$ & $6727511$ & $-600704\sqrt{95}/9$\\
19 & $10$ & $-2$ & $4608$ & $148$ & $272$ & $43$ & $-28\sqrt{6}$\\
20 & $238$ & $-14$ & $1161216$ & $3332$ & $17056$ & $3599$ & $-744\sqrt{2}$\\
21 & $9918$ & $-19$ & $-16629048064$ & $11511872$ & $10794676$ & $72929$ & $-390354\sqrt{7}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[The unprimed series]\label{thm:unprimed}
For each of the twenty-one rows of Table~\ref{tab:unprimed},
\[
S_j=\sum_{n\ge0}\frac{(A_j+B_jn)\binom{2n}n^2T_{2n}(b_j,c_j)}{m_j^n}=\frac{C_j}{\pi},
\qquad S'_j=\rho_jS_j,
\]
with absolute convergence and with $b_j$, $c_j$, $m_j$ as in Table~\ref{tab:primed}. These are the identities \textup{(IV1)--(IV21)} of \cite{SunList}.
\end{theorem}
\begin{table}[ht]
\centering\small
\caption{The unprimed series: $S_j=C_j/\pi$, the ratios $\rho_j=S'_j/S_j$ and the coordinates \eqref{eq:coordinates} of the point $z=1/m_j$.}\label{tab:unprimed}
\begin{tabular}{@{}rrrllll@{}}\toprule
$j$ & $A_j$ & $B_j$ & $C_j$ & $\rho_j$ & $u_{j}$ & $\kappa_j$\\\midrule
1 & $5$ & $26$ & $48/5$ & $-95/9$ & $-5/16$ & $53/45$\\
2 & $59$ & $340$ & $120$ & $-2/9$ & $-4/15$ & $481/480$\\
3 & $1559$ & $13940$ & $4320$ & $-1/48$ & $-1/20$ & $12961/12960$\\
4 & $1$ & $8$ & $10\sqrt{2}/3$ & $-2$ & $1/6$ & $13/12$\\
5 & $1$ & $10$ & $15\sqrt{6}/4$ & $-8/3$ & $2/5$ & $181/180$\\
6 & $899$ & $14280$ & $1155\sqrt{6}$ & $-8$ & $1/2450$ & $4901/4900$\\
7 & $13$ & $120$ & $12\sqrt{15}$ & $-1/2$ & $1/20$ & $41/40$\\
8 & $2$ & $21$ & $5\sqrt{7}/2$ & $-24$ & $1/56$ & $113/112$\\
9 & $3$ & $56$ & $30\sqrt{7}$ & $-3$ & $7/12$ & $1513/1512$\\
10 & $5$ & $56$ & $72\sqrt{7}/5$ & $-245/12$ & $5/16$ & $12961/12960$\\
11 & $1$ & $10$ & $25\sqrt{14}/24$ & $-144/25$ & $2/25$ & $4901/4900$\\
12 & $14$ & $195$ & $85\sqrt{39}/12$ & $-288$ & $1/650$ & $1301/1300$\\
13 & $263$ & $3230$ & $675\sqrt{26}/4$ & $-64/75$ & $4/325$ & $210601/210600$\\
14 & $-111$ & $520$ & $1326\sqrt{3}$ & $-1/2$ & $100/117$ & $210601/210600$\\
15 & $-149$ & $280$ & $330\sqrt{51}$ & $-34/3$ & $392/425$ & $2998801/2998800$\\
16 & $-1$ & $78$ & $741\sqrt{10}/20$ & $-25920/13$ & $1156/1805$ & $4173161/4173160$\\
17 & $3967$ & $57720$ & $2890\sqrt{19}$ & $-24/17$ & $4/1445$ & $4173161/4173160$\\
18 & $-314$ & $1615$ & $1989\sqrt{95}/4$ & $-184832/1377$ & $1369/1690$ & $374804821/374804820$\\
19 & $5$ & $34$ & $12\sqrt{6}$ & $-7/3$ & $3/8$ & $23/27$\\
20 & $1$ & $130$ & $288\sqrt{2}$ & $-31/12$ & $25/32$ & $2021/2025$\\
21 & $299$ & $2380$ & $860\sqrt{7}/3$ & $-13617/10$ & $-175/1849$ & $647149/647150$\\
\bottomrule
\end{tabular}
\end{table}
For $0<s<1$ let $\K(s)={}_2F_1(\tfrac12,\tfrac12;1;s)$ and
\begin{equation}\label{eq:tau}
\tau(s)=\frac{\K(1-s)}{\K(s)},
\end{equation}
a decreasing bijection of $(0,1)$ onto $(0,\infty)$. The Wan--Zudilin factorization \eqref{eq:WZ} attaches to every row a point $(X_j,Y_j)$ and the moduli $\alpha_j=1-X_j^2$, $\beta_j=1-Y_j^2$. The proofs of Theorems~\ref{thm:all} and~\ref{thm:unprimed} rest on the following description of these moduli.

\begin{theorem}[Moduli of the twenty-one rows]\label{thm:structure}
\textup{(i)} For $4\le j\le18$ one has $0<Y_j<X_j<1$, and there are primes $p_j,\ell_j\in\{3,5,7,13,17,19\}$, listed in Table~\ref{tab:real}, with
\[
\tau(\alpha_j)=p_j\,\tau(\beta_j),\qquad \tau(\alpha_j)\tau(\beta_j)=\frac{\ell_j}2 .
\]
The rows are permuted by the involution $j\mapsto j'$ of Table~\ref{tab:real}, for which $p_{j'}=\ell_j$, $\ell_{j'}=p_j$ and
\[
X_{j'}=X_j,\qquad Y_{j'}=\frac{1-Y_j}{1+Y_j},
\]
so that $\beta_{j'}=4Y_j/(1+Y_j)^2$ is the image of $1-\beta_j$ under Landen's transformation. In the coordinates \eqref{eq:coordinates} the involution is
\begin{equation}\label{eq:iota}
u_{j'}=\frac{1+u_j-2s_j}{1+u_j+2s_j},\qquad
\kappa_{j'}=\frac{1-(4-2\kappa_j)u_j+u_j^2}{1-2\kappa_ju_j+u_j^2},\qquad
s_j=\sqrt{\tfrac12(\kappa_j+1)u_j}=\frac{4b_j}{\sqrt{m_j}} .
\end{equation}
Its only fixed point is $j=4$.

\textup{(ii)} For $j\in\{1,2,3,21\}$ one has $|X_j|=|Y_j|=1$ and $\Rea X_j,\Rea Y_j>0$. The real numbers
\[
\ah_j=-\frac{(1-X_j)^2}{4X_j},\qquad \bh_j=-\frac{(1-Y_j)^2}{4Y_j}
\]
satisfy $0<\ah_j<\bh_j<1$ and $\tau(\ah_j)=p_j\tau(\bh_j)$, $\tau(\ah_j)\tau(\bh_j)=n_j$, where $(p_j,n_j)=(3,5)$, $(5,9)$, $(5,17)$, $(7,19)$ respectively.

\textup{(iii)} For $j\in\{19,20\}$ one has $X_j>1>Y_j>0$ and $X_j^2(1-Y_j^2)=1$. The moduli $\gamma_j=1-\beta_j$ and $\beta_j$ satisfy $\tau(\gamma_j)=p_j\tau(\beta_j)$ with $p_{19}=3$, $p_{20}=7$, so that $\tau(\beta_j)^2=1/p_j$.
\end{theorem}
\begin{table}[ht]
\centering\small
\caption{The rows with $0<Y_j<X_j<1$: degrees, partner $j'$, the value $\tau(\beta_j)^2=\ell_j/(2p_j)$, the coordinate $u_j$ and the field of $X_j$, $Y_j$.}\label{tab:real}
\begin{tabular}{@{}rrrrlll@{}}\toprule
$j$ & $p_j$ & $\ell_j$ & $j'$ & $\tau(\beta_j)^2$ & $u_j$ & field\\\midrule
4 & $3$ & $3$ & $4$ & $1/2$ & $1/6$ & $\Q(\sqrt2,\sqrt{3})$\\
5 & $5$ & $3$ & $7$ & $3/10$ & $2/5$ & $\Q(\sqrt2,\sqrt{3},\sqrt{5})$\\
6 & $3$ & $17$ & $15$ & $17/6$ & $1/2450$ & $\Q(\sqrt2,\sqrt{3},\sqrt{17})$\\
7 & $3$ & $5$ & $5$ & $5/6$ & $1/20$ & $\Q(\sqrt2,\sqrt{3},\sqrt{5})$\\
8 & $3$ & $7$ & $9$ & $7/6$ & $1/56$ & $\Q(\sqrt2,\sqrt{3},\sqrt{7})$\\
9 & $7$ & $3$ & $8$ & $3/14$ & $7/12$ & $\Q(\sqrt2,\sqrt{3},\sqrt{7})$\\
10 & $7$ & $5$ & $11$ & $5/14$ & $5/16$ & $\Q(\sqrt2,\sqrt{5},\sqrt{7})$\\
11 & $5$ & $7$ & $10$ & $7/10$ & $2/25$ & $\Q(\sqrt2,\sqrt{5},\sqrt{7})$\\
12 & $3$ & $13$ & $14$ & $13/6$ & $1/650$ & $\Q(\sqrt2,\sqrt{3},\sqrt{13})$\\
13 & $5$ & $13$ & $16$ & $13/10$ & $4/325$ & $\Q(\sqrt2,\sqrt{5},\sqrt{13})$\\
14 & $13$ & $3$ & $12$ & $3/26$ & $100/117$ & $\Q(\sqrt2,\sqrt{3},\sqrt{13})$\\
15 & $17$ & $3$ & $6$ & $3/34$ & $392/425$ & $\Q(\sqrt2,\sqrt{3},\sqrt{17})$\\
16 & $13$ & $5$ & $13$ & $5/26$ & $1156/1805$ & $\Q(\sqrt2,\sqrt{5},\sqrt{13})$\\
17 & $5$ & $19$ & $18$ & $19/10$ & $4/1445$ & $\Q(\sqrt2,\sqrt{5},\sqrt{19})$\\
18 & $19$ & $5$ & $17$ & $5/38$ & $1369/1690$ & $\Q(\sqrt2,\sqrt{5},\sqrt{19})$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Earlier work}
According to the list \cite{SunList}, the series (IV1)--(IV18) were found in February 2011 and (IV19)--(IV21), the three with $c<0$, in October 2012; the primed series were stated in \cite{Sun20}. Wan and Zudilin \cite[Theorem~3, (10)]{WZ} proved the factorization \eqref{eq:WZ} and explained how it reduces series of this type to modular equations and Legendre's relation. In \cite[Section~5.1]{WZ} the reduction is carried out for (IV4), for which the period multipliers are printed, and it is stated that the other identities of the group, which then had eighteen entries, can be proved by the same technique, at the price of heavier algebra. The list \cite{SunList}, in its version of 2014, records a detailed proof for (IV4) only and stresses that a complete proof ought to contain all details concerning the modular equations, whereas later accounts refer to \cite{WZ} for the whole of Conjecture~IV; see \cite[Section~3]{WY}, where the bimodular structure of the family is described. Related families with $T_n$ in place of $T_{2n}$ were settled by Chan, Wan and Zudilin \cite{CWZ}. The series (IV19)--(IV21) postdate \cite{WZ}, and we have found no written evaluation of them, of the entries other than (IV4), or of any primed series in the journal literature. For the first eighteen unprimed series the contribution made here is therefore a complete and uniform derivation, together with an exact certificate, of evaluations whose provability was asserted in \cite{WZ}; for (IV19)--(IV21) and for the twenty-one primed series no evaluation seems to have appeared in a journal. The anonymous public collection \cite{Atlas}, whose notes were added between 20 and 23 December 2026, contains notes with evaluations of the series of types~IV and~V and a note, \texttt{sun\_primed\_S\_zh.md}, which states the evaluations of all primed series of \cite[Conjectures~3.1--3.4]{Sun20}, among them (IV1$'$)--(IV21$'$). That note outlines a derivation from transformations of the periods of the generating functions, a differentiation with respect to two parameters and a reduction with rational coefficients, and refers to other notes of the collection for the unprimed series. We have read it in full; of the notes on type~IV we know the statements. The proofs given here do not use these notes.
Table~\ref{tab:status} records what is used from earlier work and what is proved here.
\begin{table}[ht]
\centering\small
\caption{Sources of the statements and location of the proofs.}\label{tab:status}
\begin{tabular}{@{}l l l l@{}}\toprule
Series & Stated in & Earlier proof & Proof here\\\midrule
(IV4) & \cite{SunList} & \cite[(31)]{WZ}, written out & \S\ref{s:real}\\
(IV1)--(IV3), (IV5)--(IV18) & \cite{SunList} & \cite[\S5.1]{WZ}, method stated & \S\S\ref{s:real}, \ref{s:unit}\\
(IV19)--(IV21) & \cite{SunList} & none found & \S\S\ref{s:unit}, \ref{s:neg}\\
(IV1$'$)--(IV21$'$) & \cite[Conj.~3.4]{Sun20} & announced in \cite{Atlas} & \S\S\ref{s:transfer}, \ref{s:real}--\ref{s:neg}\\\bottomrule
\end{tabular}
\end{table}

\subsection{Method of proof}\label{ss:method}
The argument has three layers, displayed in Figure~\ref{fig:deps}. The first is the differential algebra of Sections~\ref{s:ops} and~\ref{s:transfer}: operators of order four for $F$ and $H$ are derived from the three-term recurrence of the Legendre polynomials, and the identity $F=(\theta+1)(2\theta-1)H$ is inverted rationally, which turns the primed weight of row $j$ into a cubic weight $W_j$ for $F$. The second layer, Section~\ref{s:periods}, expresses $F,\theta F,\theta^2F,\theta^3F$ through the products of $\K$ and $\G=s\,\K'$ at the two moduli, and justifies the analytic continuation of the factorization to each of the twenty-one points. The third layer, Sections~\ref{s:modular}--\ref{s:neg}, is arithmetic: at every point the two moduli are tied by a modular equation of prime degree, and the larger modulus is tied to its complement by a second relation, obtained from the partner row in case~(i) of Theorem~\ref{thm:structure}, from a modular equation of degree $n_j$ in case~(ii), and from the first relation itself in case~(iii). Legendre's relation then produces $1/\pi$. The modular equations are proved from their $q$-expansions by a valence bound (Lemma~\ref{lem:modpoly}), and the relevant branch is identified by the simplicity of a real root (Lemma~\ref{lem:simpleroot}); no numerical recognition of constants is used anywhere.
\begin{figure}[ht]
\centering
\includegraphics[width=0.96\textwidth]{figures/dependencies.pdf}
\caption{Dependencies among the results. An arrow means that the result at its head uses the result at its tail.}\label{fig:deps}
\end{figure}

\subsection{Scope}
The statements concern the forty-two series of Tables~\ref{tab:primed} and~\ref{tab:unprimed} and the two-parameter family of generating functions behind them. The congruences which accompany these series in \cite{SunList,Sun20}, and the conjecture of \cite{SunList} that (IV1)--(IV18) exhaust the series of this kind with $c=1$, are not addressed; Lemma~\ref{lem:landen-inv} only explains why the entries with $m>0$ occur in pairs.

\subsection{Notation}
The letters $b,c,m,a,d,e,A,B$ are reserved for the data of Tables~\ref{tab:primed} and~\ref{tab:unprimed}. Moduli of elliptic integrals are denoted by Greek letters $\alpha,\beta,\gamma,\varepsilon$, multipliers by $\mu$ and $\nu$, and $q$ denotes the nome only. For $s\in\C\setminus[1,\infty)$,
\begin{equation}\label{eq:KG}
\K(s)={}_2F_1(\tfrac12,\tfrac12;1;s),\qquad \G(s)=s\,\K'(s),\qquad \E(s)={}_2F_1(-\tfrac12,\tfrac12;1;s),
\end{equation}
all with principal branches. Thus $\K=\frac2\pi K$ and $\E=\frac2\pi E$ in terms of the complete elliptic integrals of the first and second kind of modulus $\sqrt s$. Products of differential operators are compositions, so that $\theta u=u(\theta+1)$.

\section{The differential operators}\label{s:ops}
This section derives the equations of order four for $F$ and $H$. Both come from one recurrence for the Legendre polynomials of even index, first as operators of order five and then, after division by $4\theta-5$, as the operators $\LL_F$ and $\LL_H$.

\subsection{An even Legendre recurrence}
Let $P_n(x)$ be the Legendre polynomial with $P_n(1)=1$. The generating function $\sum_nT_n(b,c)w^n=(1-2bw+\delta w^2)^{-1/2}$ gives $T_n(b,c)=\delta^{n/2}P_n(b/\sqrt\delta)$, and for even index
\begin{equation}\label{eq:TP}
T_{2n}(b,c)=\delta^nP_{2n}(x),\qquad x^2=\frac{b^2}{\delta}=\frac{\kappa+1}2,
\end{equation}
independently of the choice of the square root. Hence, in the variable $u$,
\begin{equation}\label{eq:phi}
F=\sum_{n\ge0}\varphi_nu^n,\qquad H=\sum_{n\ge0}\frac{\varphi_n}{(n+1)(2n-1)}u^n,\qquad
\varphi_n=\frac{1}{16^n}\binom{2n}n^2P_{2n}(x),
\end{equation}
and $\varphi_n$ is a polynomial in $\kappa$.

\begin{lemma}\label{lem:even}
For $n\ge0$, with $P_{-2}=0$,
\begin{align}\label{eq:even}
&(2n+2)(2n+1)(4n-1)P_{2n+2}(x)\notag\\
&\quad=\bigl((4n+3)(4n+1)(4n-1)x^2
-4n^2(4n+3)-(2n+1)^2(4n-1)\bigr)P_{2n}(x)\\
&\qquad\quad-2n(2n-1)(4n+3)P_{2n-2}(x).\notag
\end{align}
\end{lemma}
\begin{proof}
The recurrence $(k+1)P_{k+1}=(2k+1)xP_k-kP_{k-1}$ at $k=2n+1$, $2n$ and $2n-1$ reads
\begin{align*}
(2n+2)P_{2n+2}&=(4n+3)xP_{2n+1}-(2n+1)P_{2n},\\
(2n+1)P_{2n+1}&=(4n+1)xP_{2n}-2nP_{2n-1},\\
(4n-1)xP_{2n-1}&=2nP_{2n}+(2n-1)P_{2n-2}.
\end{align*}
Multiply the first line by $(2n+1)(4n-1)$, insert the second for $(2n+1)P_{2n+1}$, and then the third for $(4n-1)xP_{2n-1}$. For $n=0$ the third line is not needed, since its contribution carries the factor $2n$.
\end{proof}

\subsection{Operators of order five}
Define, with the powers of $u$ on the left,
\begin{align}
\LL_{5,F}={}&\theta^3(\theta-1)(4\theta-5)
-\frac u{16}\,\theta(2\theta+1)(4\theta+1)\,v(\theta)
+\frac{u^2}{16}(2\theta+1)^3(2\theta+3)(4\theta+7),\label{eq:L5F}\\
\LL_{5,H}={}&\theta^3(\theta+1)(4\theta-5)
-\frac u{16}(\theta+1)(2\theta-1)(4\theta+1)\,v(\theta)
+\frac{u^2}{16}(2\theta-1)(2\theta+1)^3(4\theta+7),\label{eq:L5H}
\end{align}
where $v(t)=16\kappa t^2+8\kappa t-3\kappa-1$.

\begin{lemma}\label{lem:order5}
$\LL_{5,F}F=0$ and $\LL_{5,H}H=0$.
\end{lemma}
\begin{proof}
Replace $n$ by $n-1$ in \eqref{eq:even} and write $P_{2k}=16^k\binom{2k}k^{-2}\varphi_k$. Since $\binom{2n}n^216^{-n}=\binom{2n-2}{n-1}^216^{1-n}(2n-1)^2/(4n^2)$, multiplication by $\binom{2n-2}{n-1}^216^{1-n}(n-1)(2n-1)/8$ gives, for $n\ge1$,
\begin{equation}\label{eq:recF}
\begin{aligned}
n^3(n-1)(4n-5)\varphi_n={}&\frac{(n-1)(2n-1)(4n-3)}{16}\,v(n-1)\,\varphi_{n-1}\\
&-\frac{(2n-3)^3(2n-1)(4n-1)}{16}\,\varphi_{n-2},
\end{aligned}
\end{equation}
where we used $x^2=(\kappa+1)/2$ and the polynomial identity
\[
(4n-1)(4n-3)(4n-5)(\kappa+1)-8(n-1)^2(4n-1)-2(2n-1)^2(4n-5)=(4n-3)\,v(n-1).
\]
Relation \eqref{eq:recF} is the vanishing of the coefficient of $u^n$ in $\LL_{5,F}F$; for $n=0$ that coefficient is zero because of the factor $\theta^3$. Next put $\varphi_k=(k+1)(2k-1)h_k$ in \eqref{eq:recF} and divide by $(n-1)(2n-1)$:
\[
n^3(n+1)(4n-5)h_n=\frac{n(2n-3)(4n-3)}{16}\,v(n-1)\,h_{n-1}-\frac{(2n-5)(2n-3)^3(4n-1)}{16}h_{n-2},
\]
valid for $n\ge2$. This is the coefficient of $u^n$ in $\LL_{5,H}H=0$. The division is not allowed for $n=1$, where the claim reads $-2h_1-\frac1{16}(3\kappa+1)h_0=0$; it holds because $h_0=-1$ and $h_1=\varphi_1/2=(3\kappa+1)/32$.
\end{proof}

\subsection{The factors of order four}
Write $\LL_F=\sum_{i=0}^3u^iP_i(\theta)$ and $\LL_H=\sum_{i=0}^3u^i\widehat P_i(\theta)$, where
\begin{equation}\label{eq:PF}
\begin{aligned}
P_0(t)&=t^3(t-1),\\
P_1(t)&=-\frac{t}{16}\bigl((32\kappa+16)t^3+(48\kappa-32)t^2
 +(22\kappa+10)t+3\kappa+1\bigr),\\
P_2(t)&=\frac{2t+1}{16}\bigl((16\kappa+8)t^3+28t^2
 +(27-\kappa)t+7\bigr),\\
P_3(t)&=-\frac{(2t+1)^3(2t+3)}{16},
\end{aligned}
\end{equation}
and
\begin{equation}\label{eq:PH}
\begin{aligned}
\widehat P_0(t)&=t^3(t+1),\\
\widehat P_1(t)&=-\frac{t+1}{16}\bigl((32\kappa+16)t^3+(16\kappa-16)t^2
 -(10\kappa+6)t-3\kappa-1\bigr),\\
\widehat P_2(t)&=\frac{2t-1}{16}\bigl((16\kappa+8)t^3+(16\kappa+20)t^2
 +(11-\kappa)t+2-\kappa\bigr),\\
\widehat P_3(t)&=-\frac{(2t-1)(2t+1)^3}{16}.
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:factor}
One has
\begin{equation}\label{eq:factor}
(4\theta-5)\LL_F=(1-u)\LL_{5,F},\qquad (4\theta-5)\LL_H=(1-u)\LL_{5,H},
\end{equation}
and consequently $\LL_FF=\LL_HH=0$. In both $\LL_F$ and $\LL_H$ the coefficient of $\theta^4$ is $(1-u)\Dl$.
\end{lemma}
\begin{proof}
Write $\LL_{5,F}=\sum_{i=0}^2u^iR_i(\theta)$ and put $R_{-1}=R_3=0$. Since $(4\theta-5)u^i=u^i(4\theta+4i-5)$ and $(1-u)\sum_iu^iR_i(\theta)=\sum_iu^i(R_i(\theta)-R_{i-1}(\theta))$, the first identity in \eqref{eq:factor} is equivalent to the four polynomial identities
\[
(4t+4i-5)P_i(t)=R_i(t)-R_{i-1}(t),\qquad 0\le i\le3,
\]
which hold by expansion; for instance $i=0$ is $(4t-5)t^3(t-1)=R_0(t)$ and $i=3$ is $(4t+7)P_3(t)=-R_2(t)$. For $H$ write $\LL_{5,H}=\sum_{i=0}^2u^i\widehat R_i(\theta)$ and $\widehat R_{-1}=\widehat R_3=0$; by the same two commutation rules the second identity in \eqref{eq:factor} is equivalent to the four polynomial identities
\[
(4t+4i-5)\widehat P_i(t)=\widehat R_i(t)-\widehat R_{i-1}(t),\qquad 0\le i\le3,
\]
which also hold by expansion; here $i=0$ is $(4t-5)t^3(t+1)=\widehat R_0(t)$ and $i=3$ is $(4t+7)\widehat P_3(t)=-\widehat R_2(t)$. If $Y=\LL_FF$ or $Y=\LL_HH$, then $Y$ is a power series $\sum y_nu^n$ and $(4\theta-5)Y=0$ by Lemma~\ref{lem:order5}; hence $(4n-5)y_n=0$ for all $n$ and $Y=0$. Finally, the coefficients of $t^4$ in $P_0,P_1,P_2,P_3$ are $1$, $-(2\kappa+1)$, $2\kappa+1$ and $-1$, so that the coefficient of $\theta^4$ in $\LL_F$ is $1-(2\kappa+1)u+(2\kappa+1)u^2-u^3=(1-u)\Dl$; the polynomials $\widehat P_i$ have the same leading coefficients.
\end{proof}

\begin{remark}\label{rem:apparent}
The coefficient of $\theta^5$ in $\LL_{5,F}$ and in $\LL_{5,H}$ is $4\Dl$, which equals $8(1-\kappa)$ at $u=1$. For $\kappa\ne1$ the equations of order five are therefore non-singular at $u=1$, and by \eqref{eq:factor} every solution of an equation of order four extends analytically across $u=1$: that point is an apparent singularity of $\LL_F$ and of $\LL_H$.
\end{remark}

\section{Rational differential transfer}\label{s:transfer}
This section proves Theorem~\ref{thm:main-transfer} and makes the passage from quadratic weights for $H$ to cubic weights for $F$ explicit. The starting point is the coefficientwise identity
\begin{equation}\label{eq:DH}
F=D(\theta)H,\qquad D(t)=(t+1)(2t-1)=2t^2+t-1 ,
\end{equation}
which holds because, by \eqref{eq:FH}, the $n$-th coefficient of $H$ is the $n$-th coefficient of $F$ divided by $(n+1)(2n-1)=D(n)$, while $\theta$ multiplies the $n$-th coefficient of a power series by $n$.

\subsection{The gauge matrix}
Write $\LL_H=\sum_{i=0}^4a_i\theta^i$ with $a_i\in\Q[\kappa,u]$ and $a_4=(1-u)\Dl$. The companion matrix $M_H$ has rows $(0,1,0,0)$, $(0,0,1,0)$, $(0,0,0,1)$ and $(-a_0,-a_1,-a_2,-a_3)/a_4$, so that $\theta\vect H=M_H\vect H$; $M_F$ is defined in the same way from $\LL_F$. Define row vectors
\begin{equation}\label{eq:Grow}
g_0=(-1,1,2,0),\qquad g_{i+1}=\theta g_i+g_iM_H\quad(0\le i<3),
\end{equation}
and let $G$ be the matrix with rows $g_0,g_1,g_2,g_3$.

\begin{proof}[Proof of Theorem~\ref{thm:main-transfer}]
The first assertion is Lemma~\ref{lem:factor}. By \eqref{eq:DH}, $F=g_0\vect H$. If $\theta^iF=g_i\vect H$, then $\theta^{i+1}F=(\theta g_i)\vect H+g_i\theta\vect H=g_{i+1}\vect H$; hence $\vect F=G\vect H$. The entries of $G$ lie in $\Q(\kappa,u)$ with denominators dividing a power of $(1-u)\Dl$. Expansion of the determinant and of the matrix $\theta G+GM_H-M_FG$ gives the remaining two statements of \eqref{eq:main-gauge} as identities in $\Q(\kappa,u)$. The following construction exhibits the inverse of $G$ and proves the last assertion of the theorem.

Divide each $\widehat P_i(t)$ by $D(t)$ in $\Q[\kappa][t]$. Since $D$ has constant coefficients, this is a right division in the ring of differential operators:
\begin{equation}\label{eq:division}
\LL_H=Q(u,\theta)D(\theta)+r_0+r_1\theta,
\qquad r_0=\frac{2+6u-3u^2-u^3}{16},\quad r_1=\frac{(1+u)^3}{8},
\end{equation}
with $Q=\sum_{i=0}^3u^iQ_i(\theta)$ and
\begin{equation}\label{eq:Qi}
\begin{aligned}
Q_0(t)&=\tfrac18(4t^2+2t+1), & Q_1(t)&=-\tfrac1{16}\bigl((16\kappa+8)t^2+(16\kappa-4)t+3\kappa-5\bigr),\\
Q_3(t)&=-\tfrac18(4t^2+2t+1), & Q_2(t)&=\tfrac1{16}\bigl((16\kappa+8)t^2+12t-\kappa-1\bigr).
\end{aligned}
\end{equation}
Applying \eqref{eq:division} to $H$ gives $QF+r_0H+r_1\theta H=0$. Apply $\theta$ and use $\theta^2H=(F-\theta H+H)/2$, which is \eqref{eq:DH}:
\begin{equation}\label{eq:inverse}
M\binom H{\theta H}=-\binom{QF}{\theta(QF)+\tfrac12r_1F},\qquad
M=\begin{pmatrix}r_0&r_1\\ \theta r_0+\tfrac12r_1& r_0+\theta r_1-\tfrac12r_1\end{pmatrix},
\end{equation}
and $\det M=9u^2(1-u)^2/256$. The operator $Q$ has order two in $\theta$, so the right-hand side of \eqref{eq:inverse} involves $F,\theta F,\theta^2F,\theta^3F$ only. For $u(1-u)\ne0$ this determines two rows $\eta_0,\eta_1\in\Q(\kappa,u)^4$ with
\begin{equation}\label{eq:eta}
H=\eta_0\vect F,\qquad \theta H=\eta_1\vect F .
\end{equation}
Two further rows are obtained from $\theta^2H=(F-\theta H+H)/2$ and from its derivative with $\theta\vect F=M_F\vect F$, which requires $\Dl\ne0$; the four rows form $G^{-1}$.
\end{proof}

\subsection{Cubic weights}
For a quadratic weight $an^2+dn+e$, the identity $\theta^2H=(F-\theta H+H)/2$ gives
$a\theta^2H+d\theta H+eH=\frac a2F+(d-\frac a2)\theta H+(e+\frac a2)H$. With \eqref{eq:eta} this is the scalar product of $\vect F$ with the row
\begin{equation}\label{eq:cubic-rule}
(w_0,w_1,w_2,w_3)
=\Bigl(\tfrac a2,0,0,0\Bigr)+\Bigl(e+\tfrac a2\Bigr)\eta_0+\Bigl(d-\tfrac a2\Bigr)\eta_1 .
\end{equation}
\begin{corollary}\label{cor:cubic}
Let $z_0\ne0$ lie in the disc of convergence of $F$, with $u_0=16\delta z_0$ and $(1-u_0)\ne0$. Then, with the row \eqref{eq:cubic-rule} evaluated at $u=u_0$ and $W(t)=\sum_{i=0}^3w_it^i$,
\[
\sum_{n\ge0}\frac{(an^2+dn+e)f_nz_0^n}{(n+1)(2n-1)}=\sum_{n\ge0}W(n)f_nz_0^n .
\]
\end{corollary}
\begin{proof}
Both series converge absolutely inside the disc and equal $(a\theta^2+d\theta+e)H$ and $W(\theta)F$ at $z_0$.
\end{proof}
For row $j$ we write $W_j$ for the cubic weight given by Corollary~\ref{cor:cubic} at $z_0=1/m_j$ with $(a,d,e)=(a_j,d_j,e_j)$. For the four series of Theorem~\ref{thm:four},
\begin{equation}\label{eq:fourW}
\begin{aligned}
216\,W_1(t)&=371800t^3+536772t^2+203618t+36075,\\
9\,W_4(t)&=-2688t^3+2424t^2+533t+64,\\
36\,W_{19}(t)&=-25432t^3+37596t^2+142t-987,\\
240\,W_{20}(t)&=-642200t^3+6827932t^2-6433202t-1795283.
\end{aligned}
\end{equation}
All twenty-one weights are determined by Table~\ref{tab:nulls} below.

\begin{corollary}\label{cor:integral}
The entries of $G$ and of $G^{-1}$ lie in $\Z[\tfrac16,\kappa,u,u^{-1},(1-u)^{-1},\Dl^{-1}]$.
\end{corollary}
\begin{proof}
The rows \eqref{eq:Grow} introduce only powers of $2$, $1-u$ and $\Dl$ in denominators. In \eqref{eq:inverse} the inversion of $M$ introduces in addition only powers of $3$ and $u$, and the two remaining rows of $G^{-1}$ are obtained with $M_F$, whose denominator is $(1-u)\Dl$.
\end{proof}
Corollary~\ref{cor:integral} is a statement about the gauge matrix only; it asserts neither a Frobenius structure nor a supercongruence for truncations.

\section{Elliptic periods}\label{s:periods}
This section recalls the factorization of Wan and Zudilin, computes the derivatives $\theta^iF$ in the basis of products of periods, and continues the factorization analytically to the twenty-one points.

\subsection{The factorization}
By \cite[Theorem~3, (10)]{WZ}, for $(X,Y)$ in a neighbourhood of $(1,1)$ in $\C^2$,
\begin{equation}\label{eq:WZraw}
\sum_{n\ge0}\frac{(\frac12)_n^2}{n!^2}P_{2n}\Bigl(\frac{(X+Y)(1-XY)}{(X-Y)(1+XY)}\Bigr)\Bigl(\frac{X-Y}{1+XY}\Bigr)^{2n}
=\frac{1+XY}2\,\K(1-X^2)\,\K(1-Y^2).
\end{equation}
Because $(\frac12)_n^2/n!^2=\binom{2n}n^216^{-n}$, comparison with \eqref{eq:phi} gives
\begin{equation}\label{eq:WZ}
F=\frac{1+XY}{2}\,\K(\alpha)\K(\beta),\qquad
\alpha=1-X^2,\quad\beta=1-Y^2,
\end{equation}
where
\begin{equation}\label{eq:XY}
u=\frac{(X-Y)^2}{(1+XY)^2},\qquad
\kappa=\frac{2(X+Y)^2(1-XY)^2}{(X-Y)^2(1+XY)^2}-1 .
\end{equation}

\subsection{Derivatives}
Put
\begin{equation}\label{eq:vectorfield}
\begin{gathered}
D_0=(XY-X-Y-1)(XY+X+Y-1),\\
v_X=-\frac{X(X^2-1)(Y^2+1)}{2D_0},\qquad
v_Y=-\frac{Y(Y^2-1)(X^2+1)}{2D_0},\qquad
\partial=v_X\partial_X+v_Y\partial_Y .
\end{gathered}
\end{equation}
Differentiation of \eqref{eq:XY} gives $\partial u=u$ and $\partial\kappa=0$: the vector field $\partial$ is the lift of $\theta$ at fixed $\kappa$. The hypergeometric equation $s(1-s)\K''+(1-2s)\K'-\frac14\K=0$ yields $\G'(s)=(\frac14\K(s)+\G(s))/(1-s)$, and therefore, with
\begin{equation}\label{eq:tensor}
L_X=\begin{pmatrix}0&-2Xv_X/(1-X^2)\\-v_X/(2X)&-2v_X/X\end{pmatrix},
\qquad M_T=L_X\otimes I_2+I_2\otimes L_Y,
\end{equation}
the vector
\[
V=\bigl(\K(\alpha)\K(\beta),\ \K(\alpha)\G(\beta),\ \G(\alpha)\K(\beta),\ \G(\alpha)\G(\beta)\bigr)^{t}
\]
satisfies $\partial V=M_TV$. Define rows
\begin{equation}\label{eq:Crows}
C_0=\bigl(\tfrac12(1+XY),0,0,0\bigr),\qquad C_{i+1}=\partial C_i+C_iM_T ,
\end{equation}
and let $C$ be the matrix with rows $C_0,C_1,C_2,C_3$; its entries are rational functions of $X,Y$ with rational coefficients.

\begin{proposition}\label{prop:tensor}
Wherever \eqref{eq:WZ} holds on an open set, $\theta^iF=C_iV$ for $0\le i\le3$. Moreover
\begin{equation}\label{eq:detC}
\det C=-\frac{3X^4Y^4(X^2-Y^2)(X^2Y^2-1)(XY+1)^4
(XY-X+Y+1)(XY+X-Y+1)}{16D_0^5},
\end{equation}
and, with $\LL_F=\sum_{i=0}^4a_i\theta^i$ and \eqref{eq:XY}, $\sum_{i=0}^4a_iC_i=0$ for $C_4=\partial C_3+C_3M_T$.
\end{proposition}
\begin{proof}
The case $i=0$ is \eqref{eq:WZ}. If $\theta^iF=C_iV$, apply $\partial$: the left side becomes $\theta^{i+1}F$ because $\partial u=u$, $\partial\kappa=0$, and the right side becomes $(\partial C_i+C_iM_T)V$. The determinant and the relation $\sum_ia_iC_i=0$ are identities of rational functions of $X,Y$, verified by expansion; they are not used in the sequel.
\end{proof}

\subsection{Analytic continuation}
The parametrization \eqref{eq:XY} is inverted as follows. For real $\kappa$ and $u$ with $\Dl>0$ put $d_0=\sqrt{\Dl}>0$ and
\begin{equation}\label{eq:inverseXY}
r^2=u,\qquad w^2=\frac{1+u-d_0}2,\qquad \xi^2=\frac{1+u+d_0}2,\qquad
X=\frac{\xi+r}{1+w},\qquad Y=\frac{\xi-r}{1+w}.
\end{equation}
Then $w^2+\xi^2=1+u$, $\xi^2-w^2=d_0$ and $\xi^2w^2=\frac14((1+u)^2-\Dl)=\frac12(\kappa+1)u$. Since $\xi^2-r^2=1-w^2$, one has
\begin{equation}\label{eq:XYsym}
XY=\frac{1-w}{1+w},\qquad X+Y=\frac{2\xi}{1+w},\qquad X-Y=\frac{2r}{1+w},\qquad 1+XY=\frac2{1+w},
\end{equation}
hence $(X-Y)/(1+XY)=r$ and $(X+Y)(1-XY)/((X-Y)(1+XY))=\xi w/r$, whose square is $(\kappa+1)/2$. Thus \eqref{eq:XY} holds for every choice of the three square roots, and by \eqref{eq:XYsym}
\begin{equation}\label{eq:D0}
D_0=(XY-1)^2-(X+Y)^2=\frac{4(w^2-\xi^2)}{(1+w)^2}=-\frac{4d_0}{(1+w)^2}.
\end{equation}
Three choices of roots occur.

\begin{lemma}\label{lem:continuation}
Let $\kappa$ be real, $\kappa>-1$, and let $\varrho_\kappa$ be the smallest modulus of a root of $\Dl$, that is $\varrho_\kappa=\kappa-\sqrt{\kappa^2-1}$ for $\kappa\ge1$ and $\varrho_\kappa=1$ for $|\kappa|<1$; since the coefficient of $\theta^5$ in $\LL_{5,F}$ is $4\Dl$, the series $F$ converges for $|u|<\varrho_\kappa$. In each of the following cases the functions $X(u),Y(u)$ are continuous on the closed interval between $0$ and $u_0$ and tend to $1$ as $u\to0$; moreover \eqref{eq:WZ} and the relations $\theta^iF=C_iV$, $0\le i\le3$, hold at $u=u_0$ with the principal branches of $\K$ and $\G$.
\begin{itemize}
\item[\textup{(R)}] $\kappa>1$, $0<u_0<\varrho_\kappa$, and $r,w,\xi>0$. Then $0<Y<X<1$ for $0<u\le u_0$.
\item[\textup{(N)}] $|\kappa|<1$, $0<u_0<1$, and $r,w,\xi>0$. Then $X>1>Y>0$ for $0<u\le u_0$.
\item[\textup{(U)}] $0<\kappa<2$, $u_0<0$ with $-u_0<\varrho_\kappa$ and $-u_0\le\tfrac5{16}$, and $r=\ii\sqrt{-u}$, $w=\ii v$ with $v=\sqrt{(d_0-1-u)/2}>0$, $\xi>0$. Then
\begin{equation}\label{eq:circleXY}
X=\frac{\xi+\ii\sqrt{-u}}{1+\ii v},\qquad Y=\frac{\xi-\ii\sqrt{-u}}{1+\ii v},\qquad
\xi^2-u=1+v^2,
\end{equation}
so that $|X|=|Y|=1$, and $\Rea X>0$, $\Rea Y>0$ for $u_0\le u<0$.
\end{itemize}
\end{lemma}
\begin{proof}
In all cases $\Dl>0$ on the interval: in (R) because $u<\varrho_\kappa$ is smaller than both roots of $\Dl$, in (N) because $|\kappa|<1$, in (U) because $\kappa>0>u$. Hence $d_0$ is an analytic function of $u$ near the interval, $w^2/u=\frac12(\kappa+1)+O(u)$ and $\xi^2=1+O(u)$ are analytic in $u$, and they do not vanish on the interval by the inequalities established below for each case. Put $\sigma=\sqrt{|u|}$. Then $r/\sigma\in\{1,\ii\}$ is constant, and $w/\sigma$ and $\xi$ are analytic functions of $\sigma$ on a neighbourhood of the closed interval $[0,\sigma_0]$, $\sigma_0=\sqrt{|u_0|}$; consequently $X$ and $Y$ are analytic functions of $\sigma$ there, equal to $1$ at $\sigma=0$, provided $1+w\ne0$, which is clear in each case.

\emph{Case} (R). Here $d_0<1+u$, and $w^2>u$ is equivalent to $(1-u)^2>\Dl$, that is to $\kappa>1$. Thus $0<r<w$, $w^2<1$ and $\xi^2=1+u-w^2>r^2$, whence $Y>0$. Moreover $(1+w-r)^2-\xi^2=2(w-r)(1+w)>0$ gives $\xi+r<1+w$, that is $X<1$. So $0<Y<X<1$ and $\alpha,\beta\in(0,1)$.

\emph{Case} (N). Now $d_0<1+u$ and $w^2<u$, the latter being equivalent to $\kappa<1$; hence $0<w<r<1$ and $\xi^2=1+u-w^2>r^2$, so $Y>0$. From $(1+w-r)^2-\xi^2=2(w-r)(1+w)<0$ and $1+w-r>0$ we get $X>1$, and from $(1+w+r)^2-\xi^2=2(w+r)(1+w)>0$ we get $Y<1$. So $\alpha<0$ and $0<\beta<1$.

\emph{Case} (U). Put $\varsigma=-u\in(0,\tfrac5{16}]$. Then $\Dl=1+2\kappa\varsigma+\varsigma^2>1$, and $\Dl<(1+2\varsigma)^2$ because $\kappa<2$. Hence $v^2=\frac12(d_0-1+\varsigma)\in(0,\frac32\varsigma)$ and $\xi^2=\frac12(1-\varsigma+d_0)>1-\varsigma$; also $\xi^2+\varsigma=\frac12(1+\varsigma+d_0)=1+v^2$, which is \eqref{eq:circleXY} and gives $|X|=|Y|=1$. Finally $\Rea X=(\xi+\sqrt\varsigma\,v)/(1+v^2)>0$ and $\Rea Y=(\xi-\sqrt\varsigma\,v)/(1+v^2)>0$, since $\varsigma v^2<\frac32\varsigma^2<1-\varsigma<\xi^2$ for $\varsigma\le\frac5{16}$. A point $X=e^{\ii\phi}$ with $|\phi|<\pi/2$ has $1-X^2$ real only for $\phi=0$; so $\alpha$ and $\beta$ avoid $[1,\infty)$.

In each case $\alpha=1-X^2$ and $\beta=1-Y^2$ therefore stay in $\C\setminus[1,\infty)$, so that the four components of $V$ are analytic functions of $\sigma$ on a neighbourhood of $[0,\sigma_0]$. By \eqref{eq:D0} the polynomial $D_0$ does not vanish along the path. The entries of $C$ are polynomials in $X$, $Y$ and $D_0^{-1}$: this holds for $v_X$, $v_Y$ and for the entries of $L_X$ and $L_Y$, which are $0$, $-X^2(Y^2+1)/D_0$, $(X^2-1)(Y^2+1)/(4D_0)$, $(X^2-1)(Y^2+1)/D_0$ and their analogues with $X$ and $Y$ exchanged. Hence the rows $C_i(X(\sigma),Y(\sigma))$ are analytic as well. The functions $\theta^iF$ are analytic in $u$ for $|u|<\varrho_\kappa$. For small $\sigma$ the point $(X,Y)$ lies in the neighbourhood of $(1,1)$ on which \eqref{eq:WZraw} holds, and there $\theta^iF=C_iV$ by Proposition~\ref{prop:tensor}. By the identity theorem these four relations persist on the whole interval; the case $i=0$ is \eqref{eq:WZ}.
\end{proof}

\begin{lemma}\label{lem:convergence}
For complex $b,c$ one has $|T_{2n}(b,c)|\le(|b|+2\sqrt{|c|})^{2n}$, and $\binom{2n}n^2\le16^n$. Hence all series in Theorems~\ref{thm:four}--\ref{thm:unprimed} and all series $\sum_nn^if_nz_0^n$ converge absolutely as soon as
\begin{equation}\label{eq:convergence}
16(|b|+2\sqrt{|c|})^2|z_0|<1 ,
\end{equation}
and \eqref{eq:convergence} holds for $z_0=1/m_j$ in all twenty-one rows. For $c>0$ the left side of \eqref{eq:convergence} equals $|u_0|/\varrho_\kappa$.
\end{lemma}
\begin{proof}
$T_{2n}(b,c)$ is the constant term of $(x+b+c/x)^{2n}$; on the circle $|x|=\sqrt{|c|}$ the modulus of $x+b+c/x$ is at most $|b|+2\sqrt{|c|}$. For $c>0$, $(b+2\sqrt c)^2=\delta(\kappa+\sqrt{\kappa^2-1})$. The twenty-one values of the left side of \eqref{eq:convergence} are rational or quadratic numbers, the largest being $2401/2601$ for $j=15$.
\end{proof}

\section{Modular equations, multipliers and Legendre's relation}\label{s:modular}
The evaluations require four kinds of input about the moduli: Legendre's relation, which is the only source of the constant $\pi$; modular polynomials of prime degree together with a criterion that identifies the branch on which two moduli lie; the multipliers attached to such a branch; and three transformations of $\K$ which bring the points of Lemma~\ref{lem:continuation} to real moduli. They are established in this section, independently of the particular series.

\subsection{The modular function \texorpdfstring{$\lambda$}{lambda}}
For $\tau$ in the upper half-plane $\mathbb H$ put $q=e^{\pi\ii\tau}$ and
\begin{equation}\label{eq:lambda}
\lambda(\tau)=16q\prod_{n\ge1}\Bigl(\frac{1+q^{2n}}{1+q^{2n-1}}\Bigr)^{8}=16q-128q^2+704q^3-3072q^4+\cdots,
\end{equation}
see \cite[(23.15.6), (23.17.4), (23.17.7)]{DLMF}. Three classical facts are used; see \cite[Chapter~VII]{Chand} and \cite[(22.2.1), (22.2.2)]{DLMF}.
\begin{itemize}
\item[($\lambda$1)] $\lambda$ is invariant under $\Gamma(2)$, the group of matrices in $\mathrm{SL}_2(\Z)$ congruent to the identity modulo $2$, and induces a bijection of $\Gamma(2)\backslash\mathbb H$ onto $\C\setminus\{0,1\}$. The compactified quotient $X(2)$ has three cusps, represented by $\infty$, $0$, $1$, at which $\lambda$ takes the values $0$, $1$, $\infty$; hence $\lambda\colon X(2)\to\mathbb P^1$ is an isomorphism, and $q$ is a local parameter at the cusp $\infty$.
\item[($\lambda$2)] The coefficients in \eqref{eq:lambda} are integers, so that $\overline{\lambda(\tau)}=\lambda(-\bar\tau)$.
\item[($\lambda$3)] For $t>0$ the value $\lambda(\ii t)$ lies in $(0,1)$, is strictly decreasing in $t$, and $\tau(\lambda(\ii t))=t$ in the notation \eqref{eq:tau}. Thus $s\mapsto\tau(s)$ and $t\mapsto\lambda(\ii t)$ are mutually inverse bijections between $(0,1)$ and $(0,\infty)$.
\end{itemize}

\subsection{Legendre's relation}
With $\E$ as in \eqref{eq:KG}, the formula $\dd K/\dd k=(E-k'^2K)/(kk'^2)$ \cite[(19.4.1)]{DLMF} and Legendre's relation \cite[(19.7.1)]{DLMF} read, in the present normalization and for $0<s<1$,
\begin{align}
\E(s)&=(1-s)\bigl(\K(s)+2\G(s)\bigr),\label{eq:EKG}\\
\E(s)\K(1-s)+\E(1-s)\K(s)-\K(s)\K(1-s)&=\frac2\pi .\label{eq:Legendre}
\end{align}
Two consequences are needed. The first is the Wronskian form of \eqref{eq:Legendre}; the second is the form in which the relation is applied at the special points.

\begin{lemma}\label{lem:wronskian}
For $0<s<1$,
\[
\tau'(s)=-\frac{1}{\pi\,s(1-s)\,\K(s)^2}.
\]
\end{lemma}
\begin{proof}
Write $\K=\K(s)$, $\G=\G(s)$ and $\tau=\tau(s)$. Differentiation of $\K(1-s)=\tau\K$ with respect to $s$ gives $-\K'(1-s)=\tau'\K+\tau\G/s$, where $\K'(1-s)$ is the derivative of $\K$ evaluated at $1-s$. Hence $\G(1-s)=(1-s)\K'(1-s)=-(1-s)(\tau'\K+\tau\G/s)$, and by \eqref{eq:EKG}
\[
\E(s)=(1-s)(\K+2\G),\qquad
\E(1-s)=s\bigl(\K(1-s)+2\G(1-s)\bigr)=s\tau\K-2s(1-s)\tau'\K-2(1-s)\tau\G .
\]
Inserting these expressions and $\K(1-s)=\tau\K$ into the left-hand side of \eqref{eq:Legendre} gives
\[
(1-s)(\K+2\G)\tau\K+\bigl(s\tau\K-2s(1-s)\tau'\K-2(1-s)\tau\G\bigr)\K-\tau\K^2=-2s(1-s)\tau'\K^2 ,
\]
which equals $2/\pi$.
\end{proof}

\begin{lemma}[Complementary periods]\label{lem:complement}
Let $0<B<1$, and let $c(b)$ and $\nu(b)$ be real-analytic functions near $b=B$ such that
\[
\K(c(b))=\nu(b)\,\K(b),\qquad c(B)=1-B,\qquad c'(B)\ne0 .
\]
Then, with $\K=\K(B)$, $\G=\G(B)$ and all functions evaluated at $b=B$,
\begin{equation}\label{eq:complement}
\frac{B(1-B)\nu'}{c'}\,\K^2+(1-B)\,\nu\Bigl(1+\frac1{c'}\Bigr)\K\G=\frac1\pi .
\end{equation}
In particular, if $c'(B)=1$, then
\begin{equation}\label{eq:complement1}
\nu\Bigl(B(1-B)\frac{\nu'}{\nu}\,\K^2+2(1-B)\,\K\G\Bigr)=\frac1\pi .
\end{equation}
\end{lemma}
\begin{proof}
Differentiation of $\K(c(b))=\nu(b)\K(b)$ at $b=B$ gives $c'\,\K'(1-B)=\nu'\K+\nu\G/B$, hence $\G(1-B)=(1-B)\K'(1-B)=(1-B)(\nu'\K+\nu\G/B)/c'$. By \eqref{eq:EKG},
\begin{align*}
\E(B)&=(1-B)(\K+2\G),\\
\E(1-B)&=B\bigl(\nu\K+2\G(1-B)\bigr)=B\nu\K+\frac{2B(1-B)\nu'}{c'}\K+\frac{2(1-B)\nu}{c'}\G .
\end{align*}
With $\K(1-B)=\nu\K$ the left-hand side of \eqref{eq:Legendre} at $s=B$ becomes
\begin{multline*}
(1-B)(\K+2\G)\nu\K+B\nu\K^2+\frac{2B(1-B)\nu'}{c'}\K^2+\frac{2(1-B)\nu}{c'}\K\G-\nu\K^2\\
=\frac{2B(1-B)\nu'}{c'}\K^2+2(1-B)\nu\Bigl(1+\frac1{c'}\Bigr)\K\G .
\end{multline*}
Division by $2$ gives \eqref{eq:complement}.
\end{proof}
The hypothesis $c(B)=1-B$ concerns a single point; the function $c$ is not $b\mapsto1-b$, for which \eqref{eq:complement} reduces to Lemma~\ref{lem:wronskian}. In every application below $c$ is an algebraic function of $b$ with $c'(B)=1$.

\subsection{Modular polynomials}
The following lemma replaces the citation of individual modular equations by a finite verification.

\begin{lemma}\label{lem:modpoly}
Let $p$ be an odd prime, and let $P\in\C[a,b]$ be monic of degree $p+1$ in $a$ and of degree at most $p+1$ in $b$. Suppose that the expansion of $P(\lambda(p\tau),\lambda(\tau))$ in powers of $q$ vanishes to order greater than $2(p+1)^2$. Then, for all $\tau\in\mathbb H$,
\begin{equation}\label{eq:Phifactor}
P(a,\lambda(\tau))=\bigl(a-\lambda(p\tau)\bigr)\prod_{k=0}^{p-1}\Bigl(a-\lambda\Bigl(\frac{\tau+2k}{p}\Bigr)\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $\Gamma=\Gamma(2)\cap\Gamma_0(p)$. The function $\lambda(p\tau)$ is invariant under $\Gamma$: if $\bigl(\begin{smallmatrix}x&y\\z&w\end{smallmatrix}\bigr)\in\Gamma$, then $p\cdot\frac{x\tau+y}{z\tau+w}=\frac{x(p\tau)+py}{(z/p)(p\tau)+w}$ and $\bigl(\begin{smallmatrix}x&py\\z/p&w\end{smallmatrix}\bigr)\in\Gamma(2)$, because $p$ is odd. Hence $g(\tau)=P(\lambda(p\tau),\lambda(\tau))$ is a meromorphic function on the compact Riemann surface $X(\Gamma)$, holomorphic on $\mathbb H$. The index of $\Gamma$ in $\Gamma(2)$ is $p+1$, so by ($\lambda$1) the function $\lambda(\tau)$ has degree $p+1$ on $X(\Gamma)$; the same holds for $\lambda(p\tau)$, which is the pull-back of $\lambda$ under the isomorphism $\tau\mapsto p\tau$ of $X(\Gamma)$ onto $X(\Gamma(2)\cap\Gamma^0(p))$. At every point of $X(\Gamma)$ the order of the pole of $g$ is at most $p+1$ times the sum of the pole orders of $\lambda(p\tau)$ and $\lambda(\tau)$ there. Thus $g$ has at most $2(p+1)^2$ poles, counted with multiplicity. The stabilizer of $\infty$ in $\Gamma$ is generated by $\pm\bigl(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\bigr)$, so $q$ is a local parameter of $X(\Gamma)$ at the cusp $\infty$, and by hypothesis $g$ vanishes there to order greater than $2(p+1)^2$. A nonzero meromorphic function has as many zeros as poles; therefore $g=0$.

For $\gamma\in\Gamma(2)$ the identity $g(\gamma\tau)=0$ reads $P(\lambda(p\gamma\tau),\lambda(\tau))=0$. For $\gamma=\bigl(\begin{smallmatrix}x&y\\2&w\end{smallmatrix}\bigr)\in\Gamma(2)$ with $w\equiv4k\pmod p$ one has
\[
\begin{pmatrix}p&0\\0&1\end{pmatrix}\gamma=\begin{pmatrix}px&y-2kx\\2&(w-4k)/p\end{pmatrix}\begin{pmatrix}1&2k\\0&p\end{pmatrix},
\]
and the first factor on the right lies in $\Gamma(2)$; such $\gamma$ exists for every $k$, for instance with $w=4k+p$ and $x\equiv w^{-1}\pmod4$. Hence $\lambda(p\gamma\tau)=\lambda((\tau+2k)/p)$, and the $p+1$ functions in \eqref{eq:Phifactor} are roots of $P(a,\lambda(\tau))$. Their expansions begin with $16q^{p}$ and $16e^{2\pi\ii k/p}q^{1/p}$, so they are distinct, and \eqref{eq:Phifactor} follows because $P$ is monic of degree $p+1$ in $a$.
\end{proof}

\begin{proposition}\label{prop:Phi}
For each $p\in\{3,5,7,13,17,19\}$ there is a polynomial $\Phi_p\in\Z[a,b]$, symmetric in $a$ and $b$, monic of degree $p+1$ in each variable, which satisfies the hypothesis of Lemma~\ref{lem:modpoly}. For $p=3$,
\begin{equation}\label{eq:Phi3}
\begin{aligned}
\Phi_3={}&a^4+b^4-256a^3b^3+384(a^3b^2+a^2b^3)-132(a^3b+ab^3)\\
&-762a^2b^2+384(a^2b+ab^2)-256ab .
\end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
The six polynomials are produced by the following eliminations, and the hypothesis of Lemma~\ref{lem:modpoly}, namely the vanishing of the coefficients of $q^0,\dots,q^{2(p+1)^2}$ in $\Phi_p(\lambda(p\tau),\lambda(\tau))$, is checked with the integer series \eqref{eq:lambda}; so are the degrees, the leading coefficient and the symmetry. Write $S^2=ab$, $T^2=(1-a)(1-b)$, and for a polynomial $E(S,T)$ let $\mathrm N(E)\in\Z[a,b]$ be the product of $E(\pm S,\pm T)$ over the four choices of signs. Put $P=1-S-T$, $Q=64(S+T-ST)$ and $R=32ST$. Then
\begin{align*}
\Phi_3&=\Res_t\bigl(a(1+2t)-t^3(2+t),\ b(1+2t)^3-t(2+t)^3\bigr)\ \text{made monic in }a,\\
\Phi_7&=\Res_v\bigl(v^8-ab,\ (1-v)^8-(1-a)(1-b)\bigr),\\
\Phi_{13}&=\mathrm N\bigl(P(P^3+8R)^2-R(11P^2+Q)^2\bigr),\\
\Phi_{17}&=\mathrm N\bigl(\Res_v(P^3-v(10P^2+Q)+13v^2P+12R,\ v^3-R)\bigr),\\
\Phi_{19}&=\mathrm N\bigl(\Res_w(\Res_v(\widetilde P^5-7\widetilde P^2\widetilde R-\widetilde Q\widetilde R,\ v^2-S),\ w^2-T)\bigr),
\end{align*}
where $\widetilde P=1-v-w$, $\widetilde Q=16(v+w-vw)$, $\widetilde R=16vw$; and $\mathrm N((1-S-T)^6-1024S^2T^2)$ is the product of two polynomials of degree $6$ in $a$, exactly one of which satisfies the hypothesis; this factor, made monic, is $\Phi_5$. The expressions under the eliminations are classical modular equations of Ramanujan and his predecessors \cite[Chapters 19 and 20]{Berndt}; they motivate the construction and are not used in the proof. The polynomials have $11$, $27$, $51$, $171$, $291$ and $363$ terms and are stored in the archive of Section~\ref{scode}.
\end{proof}
In what follows $\Phi_p$ denotes the polynomial of Proposition~\ref{prop:Phi}; by Lemma~\ref{lem:modpoly} it is the modular polynomial of degree $p$ for $\lambda$.

\begin{lemma}[Simple real roots]\label{lem:simpleroot}
Let $p\in\{3,5,7,13,17,19\}$ and $0<a_0<b_0<1$ with
\[
\Phi_p(a_0,b_0)=0,\qquad \partial_a\Phi_p(a_0,b_0)\ne0 .
\]
Then $\tau(a_0)=p\,\tau(b_0)$. Moreover the function $a(b)=\lambda(\ii p\,\tau(b))$, $0<b<1$, is real-analytic and increasing, satisfies $\Phi_p(a(b),b)=0$ and $a(b_0)=a_0$, and its derivatives at $b_0$ are obtained by implicit differentiation:
\begin{equation}\label{eq:jets}
a'=-\frac{\partial_b\Phi_p}{\partial_a\Phi_p},\qquad
a''=-\frac{\partial_a^2\Phi_p\,a'^2+2\,\partial_a\partial_b\Phi_p\,a'+\partial_b^2\Phi_p}{\partial_a\Phi_p}\qquad\text{at }(a_0,b_0).
\end{equation}
\end{lemma}
\begin{proof}
Put $t=\tau(b_0)$, so that $b_0=\lambda(\ii t)$ by ($\lambda$3). By \eqref{eq:Phifactor} the roots of $\Phi_p(a,b_0)$, with multiplicity, are $\lambda(\ii pt)$ and $\lambda_k=\lambda((\ii t+2k)/p)$, where $k$ runs over the residues modulo $p$; indeed $\lambda_k$ depends only on $k$ modulo $p$ by ($\lambda$1). By ($\lambda$2), $\overline{\lambda_k}=\lambda((\ii t-2k)/p)=\lambda_{-k}$. If the real number $a_0$ were equal to $\lambda_k$ with $k\not\equiv0$, it would also be equal to $\lambda_{-k}$, and since $k\not\equiv-k\pmod p$ it would be a root of multiplicity at least two, contrary to the hypothesis. Hence $a_0=\lambda(\ii pt)$ or $a_0=\lambda_0=\lambda(\ii t/p)$. The second value exceeds $b_0$ by ($\lambda$3), so $a_0=\lambda(\ii pt)$, that is $\tau(a_0)=p\,\tau(b_0)$. The function $a(b)$ is real-analytic by ($\lambda$3), increasing because $\tau$ and $t\mapsto\lambda(\ii t)$ are decreasing, and satisfies $\Phi_p(a(b),b)=0$ by \eqref{eq:Phifactor}. Differentiating this identity twice at $b_0$ gives \eqref{eq:jets}.
\end{proof}
The hypothesis of simplicity cannot be omitted: at special points two complex conjugate branches $a_k$, $a_{-k}$ of the modular correspondence may meet in a real point of the unit square.

\subsection{Multipliers}
Let $p$ be an odd prime, and let $a(b)=\lambda(\ii p\,\tau(b))$ for $0<b<1$, so that $0<a<b$ and $\tau(a)=p\,\tau(b)$. The \emph{multiplier} of the branch is
\begin{equation}\label{eq:multiplier}
m(b)=\frac{\K(a(b))}{\K(b)}>0 .
\end{equation}
\begin{lemma}\label{lem:multipliers}
On the branch $a=a(b)$ one has $a'>0$,
\begin{equation}\label{eq:m2}
m^2=\frac{a'\,b(1-b)}{p\,a(1-a)},
\end{equation}
and
\begin{equation}\label{eq:h0h1}
\K(a)=m\,\K(b),\qquad \G(a)=m\bigl(h_0\K(b)+h_1\G(b)\bigr),
\end{equation}
where
\begin{equation}\label{eq:hdef}
h_1=\frac{a}{a'b},\qquad
h_0=\frac{a}{a'}\cdot\frac{m'}{m}=\frac{a}{2a'}\Bigl(\frac{a''}{a'}+\frac{1-2b}{b(1-b)}-\frac{(1-2a)a'}{a(1-a)}\Bigr).
\end{equation}
\end{lemma}
\begin{proof}
Differentiating $\tau(a(b))=p\,\tau(b)$ and using Lemma~\ref{lem:wronskian} twice,
\[
\frac{a'}{a(1-a)\K(a)^2}=\frac{p}{b(1-b)\K(b)^2},
\]
which shows $a'>0$ and gives \eqref{eq:m2}. Differentiating $\K(a(b))=m(b)\K(b)$ gives $a'\K'(a)=m'\K(b)+m\G(b)/b$, that is
\[
\G(a)=a\K'(a)=\frac{a}{a'}\Bigl(m'\K(b)+\frac mb\G(b)\Bigr)=m\Bigl(\frac{a}{a'}\frac{m'}{m}\K(b)+\frac{a}{a'b}\G(b)\Bigr).
\]
The second expression for $h_0$ is the logarithmic derivative of \eqref{eq:m2}.
\end{proof}
At a point $(a_0,b_0)$ as in Lemma~\ref{lem:simpleroot} the numbers $m^2$, $h_0$ and $h_1$ are therefore rational functions of $a_0$, $b_0$ with rational coefficients, computed from $\Phi_p$ by \eqref{eq:jets}, \eqref{eq:m2} and \eqref{eq:hdef}. We call $h_0$, $h_1$ the \emph{normalized multipliers} of the point. Note that $m'/m=h_0a'/a$.

\subsection{The cubic parametrization}
For one of the twenty-one rows a relation of degree $9$ is needed. It is obtained by composing two relations of degree $3$, for which the following rational parametrization is convenient.
\begin{lemma}\label{lem:cubic}
For $0<t<1$ put
\[
a_3(t)=\frac{t^3(2+t)}{1+2t},\qquad b_3(t)=\frac{t(2+t)^3}{(1+2t)^3}.
\]
Then $0<a_3(t)<b_3(t)<1$, $\tau(a_3(t))=3\,\tau(b_3(t))$ and $\K(b_3(t))=(1+2t)\,\K(a_3(t))$.
\end{lemma}
\begin{proof}
One has $a_3/b_3=t^2(1+2t)^2/(2+t)^2<1$, because $t(1+2t)<2+t$ for $0<t<1$, and
\begin{equation}\label{eq:cubic1}
1-b_3=\frac{(1-t)^3(1+t)}{(1+2t)^3},\qquad 1-a_3=\frac{(1-t)(1+t)^3}{1+2t},
\end{equation}
so that $0<a_3<b_3<1$. By construction $\Phi_3(a_3(t),b_3(t))=0$. The roots in \eqref{eq:Phifactor} are distinct functions of $\tau$, so the discriminant of $\Phi_3$ with respect to $a$ is a nonzero polynomial in $b$; since $b_3$ is not constant, $\partial_a\Phi_3(a_3(t),b_3(t))\ne0$ for all but finitely many $t$. Lemma~\ref{lem:simpleroot} gives $\tau(a_3(t))=3\tau(b_3(t))$ for these $t$, and then for all $t\in(0,1)$ by continuity. The derivatives are
\[
\frac{\dd a_3}{\dd t}=\frac{6t^2(1+t)^2}{(1+2t)^2},\qquad \frac{\dd b_3}{\dd t}=\frac{2(1-t)^2(2+t)^2}{(1+2t)^4},
\]
whence $a'=\dd a_3/\dd b_3=3t^2(1+t)^2(1+2t)^2/((1-t)^2(2+t)^2)$. Inserting this and \eqref{eq:cubic1} into \eqref{eq:m2} with $p=3$ gives $m^2=(1+2t)^{-2}$, and $m>0$.
\end{proof}

\subsection{Three transformations}
The moduli $\alpha=1-X^2$, $\beta=1-Y^2$ attached to a row are not always real numbers in $(0,1)$. The following identities reduce the remaining cases to such moduli.
\begin{lemma}\label{lem:transf}
\textup{(L)} For $0<y<1$,
\[
\K\Bigl(\frac{4y}{(1+y)^2}\Bigr)=(1+y)\,\K(y^2),\qquad \tau\Bigl(\frac{4y}{(1+y)^2}\Bigr)=\frac12\,\tau(y^2).
\]
\textup{(P)} For $x>1$, with $\gamma=1-x^{-2}$,
\[
\K(1-x^2)=\frac1x\,\K(\gamma),\qquad
\G(1-x^2)=\frac1x\Bigl(\frac{1-x^2}{2x^2}\,\K(\gamma)+\frac1{x^2}\,\G(\gamma)\Bigr).
\]
\textup{(D)} For $\Rea x>0$, with $\ah=-(1-x)^2/(4x)$ and the principal value of $x^{1/2}$,
\[
\K(1-x^2)=x^{-1/2}\,\K(\ah),\qquad
\G(1-x^2)=x^{-1/2}\Bigl(\frac{1-x^2}{4x^2}\,\K(\ah)+\frac{(1+x)^2}{2x^2}\,\G(\ah)\Bigr).
\]
If $x=e^{\ii\phi}$ with $|\phi|<\pi/2$, then $\ah=\sin^2(\phi/2)\in[0,\tfrac12)$.
\end{lemma}
\begin{proof}
(L) The first identity is Landen's transformation \cite[(19.8.12)]{DLMF}, written for the modulus $k_1=y$ and $k=2\sqrt y/(1+y)$, for which $k'=(1-y)/(1+y)$. Applied to $y_1=(1-y)/(1+y)$, for which $4y_1/(1+y_1)^2=1-y^2$ and $1+y_1=2/(1+y)$, it gives $\K(1-y^2)=\frac{2}{1+y}\K\bigl((\frac{1-y}{1+y})^2\bigr)$. Since $1-4y/(1+y)^2=((1-y)/(1+y))^2$,
\[
\tau\Bigl(\frac{4y}{(1+y)^2}\Bigr)=\frac{\K\bigl((\frac{1-y}{1+y})^2\bigr)}{\K\bigl(\frac{4y}{(1+y)^2}\bigr)}=\frac{\frac{1+y}2\K(1-y^2)}{(1+y)\K(y^2)}=\frac12\tau(y^2).
\]
(P) Pfaff's transformation \cite[(15.8.1)]{DLMF} gives $\K(z)=(1-z)^{-1/2}\K(z/(z-1))$ for $z\notin[1,\infty)$; take $z=1-x^2$. Differentiation with respect to $x$, with $\dd\gamma/\dd x=2x^{-3}$, gives $-2x\K'(1-x^2)=-x^{-2}\K(\gamma)+2x^{-4}\K'(\gamma)$; multiply by $-(1-x^2)/(2x)$ and use $\K'(\gamma)=\G(\gamma)/\gamma$ with $\gamma=(x^2-1)/x^2$.

(D) For $0<x<1$ the first identity of (L) with $y=(1-x)/(1+x)$ reads $\K(1-x^2)=\frac{2}{1+x}\K(y^2)$. Both sides are analytic for $\Rea x>0$, where $|y|<1$ and $1-x^2\notin[1,\infty)$, so the identity holds there. Pfaff's transformation with $z=y^2$ gives $\K(y^2)=(1-y^2)^{-1/2}\K(y^2/(y^2-1))$, and $1-y^2=4x/(1+x)^2$, $y^2/(y^2-1)=-(1-x)^2/(4x)=\ah$. The function $(1+x)(1-y^2)^{1/2}/(2x^{1/2})$ is analytic and of square $1$ on the half-plane and equals $1$ at $x=1$; hence $(1-y^2)^{-1/2}=(1+x)/(2x^{1/2})$ and $\K(1-x^2)=x^{-1/2}\K(\ah)$. Differentiating, with $\dd\ah/\dd x=(1-x^2)/(4x^2)$,
\[
-2x\,\K'(1-x^2)=-\tfrac12x^{-3/2}\K(\ah)+x^{-1/2}\,\frac{1-x^2}{4x^2}\,\K'(\ah),\qquad \K'(\ah)=\frac{\G(\ah)}{\ah}=-\frac{4x}{(1-x)^2}\,\G(\ah),
\]
and multiplication by $-(1-x^2)/(2x)$ gives the formula for $\G(1-x^2)$. The last assertion follows from $(1-x)^2/x=(x^{-1/2}-x^{1/2})^2=-4\sin^2(\phi/2)$.
\end{proof}

\subsection{Period rows}
Let $(X,Y)$ be the point attached by Lemma~\ref{lem:continuation} to $z_0$, so that $\theta^iF=C_iV$ there. For a cubic $W(t)=\sum_{i=0}^3w_it^i$ put
\begin{equation}\label{eq:zeta}
\mathcal S(W)=\sum_{n\ge0}W(n)f_nz_0^n,\qquad
\vect\zeta(W)=(\zeta_0,\zeta_1,\zeta_2,\zeta_3)=\sum_{i=0}^3w_i\,C_i(X,Y),\qquad
\mathcal S(W)=\vect\zeta(W)\,V ,
\end{equation}
the last equality being the relations $\theta^iF=C_iV$.
The entries of $\vect\zeta(W)$ lie in the field generated by $X$, $Y$ and the coefficients of $W$. In each of the three geometries the vector $V$ is expressed through $\K(B)^2$, $\K(B)\G(B)$, $\G(B)^2$ for one real modulus $B\in(0,1)$, and the evaluation consists in comparing the resulting row of three coefficients with the row of \eqref{eq:complement1}.

\section{The rows with real moduli}\label{s:real}
Throughout this section $(u,\kappa)$ satisfies the hypotheses of case (R) of Lemma~\ref{lem:continuation}, $(X,Y)$ is the corresponding point, and $\alpha=1-X^2$, $\beta=1-Y^2$, so that $0<\alpha<\beta<1$. We write $\K=\K(\beta)$ and $\G=\G(\beta)$. The fifteen rows $4\le j\le18$ are of this kind. Two modular relations are needed at each point; the second one turns out to be the first relation of another row.

\subsection{The Landen involution}
The following lemma explains the pairing of the rows in Table~\ref{tab:real}.
\begin{lemma}\label{lem:landen-inv}
Put $s=\xi w=\sqrt{\tfrac12(\kappa+1)u}$ and
\begin{equation}\label{eq:iota-general}
u^*=\frac{1+u-2s}{1+u+2s},\qquad \kappa^*=\frac{1-(4-2\kappa)u+u^2}{1-2\kappa u+u^2}.
\end{equation}
Then $(u^*,\kappa^*)$ satisfies the hypotheses of case \textup{(R)}, the corresponding point is
\[
(X^*,Y^*)=\Bigl(X,\ \frac{1-Y}{1+Y}\Bigr),
\]
and $(u^{**},\kappa^{**})=(u,\kappa)$. Consequently $\beta^*=1-Y^{*2}=4Y/(1+Y)^2$ satisfies
\begin{equation}\label{eq:betastar}
0<\alpha<\beta^*<1,\qquad \K(\beta^*)=(1+Y)\,\K(1-\beta),\qquad \tau(\beta^*)=\frac{1}{2\tau(\beta)} .
\end{equation}
\end{lemma}
\begin{proof}
With $r,w,\xi>0$ as in \eqref{eq:inverseXY} put
\[
r^*=\frac{\xi-w}{\xi+w},\qquad w^*=\frac{1-r}{\xi+w},\qquad \xi^*=\frac{1+r}{\xi+w}.
\]
These numbers are positive, because $\xi^2-w^2=d_0>0$ and $r^2=u<1$, and $r^*<1$. Since $(\xi\mp w)^2=1+u\mp2s$, one has $r^{*2}=u^*$. Further
\begin{gather*}
w^{*2}+\xi^{*2}=\frac{2(1+u)}{1+u+2s}=1+u^*,\qquad
\xi^{*2}-w^{*2}=\frac{4r}{(\xi+w)^2}>0,\\
\xi^{*2}w^{*2}=\frac{(1-u)^2}{(\xi+w)^4}=\frac{(1-u)^2}{\Dl}\cdot u^* ,
\end{gather*}
the last equality because $\Dl=d_0^2=(\xi-w)^2(\xi+w)^2$. From \eqref{eq:iota-general},
\begin{equation}\label{eq:kappastar}
\kappa^*+1=\frac{2(1-u)^2}{\Dl},\qquad \kappa^*-1=\frac{4u(\kappa-1)}{\Dl}>0 .
\end{equation}
Hence $\xi^{*2}w^{*2}=\frac12(\kappa^*+1)u^*$, and therefore $(\xi^{*2}-w^{*2})^2=(1+u^*)^2-2(\kappa^*+1)u^*=1-2\kappa^*u^*+u^{*2}$. Thus $1-2\kappa^*u^*+u^{*2}>0$ with $0<u^*<1$, which means that $u^*$ is smaller than the smaller root $\varrho_{\kappa^*}$ of this quadratic polynomial; together with $\kappa^*>1$ these are the hypotheses of case (R). Moreover $r^*,w^*,\xi^*$ are the positive square roots attached to $(u^*,\kappa^*)$ by \eqref{eq:inverseXY}, with $d_0^*=\xi^{*2}-w^{*2}$. The corresponding point is
\[
X^*=\frac{\xi^*+r^*}{1+w^*}=\frac{1+r+\xi-w}{1-r+\xi+w},\qquad
Y^*=\frac{\xi^*-r^*}{1+w^*}=\frac{1+r-\xi+w}{1-r+\xi+w}.
\]
Now $(1+r+\xi-w)(1+w)-(\xi+r)(1-r+\xi+w)=1+r^2-w^2-\xi^2=0$, so $X^*=X$; and $(1-Y)/(1+Y)=(1+w-\xi+r)/(1+w+\xi-r)=Y^*$. The map $Y\mapsto(1-Y)/(1+Y)$ is an involution, and a point of case (R) determines $(u,\kappa)$ by \eqref{eq:XY}; hence $(u^{**},\kappa^{**})=(u,\kappa)$. Finally $0<Y^*<X^*=X<1$ gives $0<\alpha<\beta^*<1$, and the two remaining assertions of \eqref{eq:betastar} are Lemma~\ref{lem:transf}(L) with $y=Y$, because $Y^2=1-\beta$ and $\tau(1-\beta)=1/\tau(\beta)$.
\end{proof}
\begin{remark}\label{rem:bm}
For $c=1$ and $m=M^2$ with $M>0$ one has $\kappa+1=2b^2/\delta$, $\kappa-1=8/\delta$, $u=16\delta/M^2$ and $s=4b/M$. By \eqref{eq:kappastar}, $(\kappa^*+1)/(\kappa^*-1)=(1-u)^2M^2/256$, so $(u^*,\kappa^*)$ belongs to the parameters
\[
b^*=\frac{M^2-16b^2+64}{8M},\qquad c^*=1,\qquad m^*=\frac{16(b^{*2}-4)}{u^*},\qquad u^*=\frac{(M-4b)^2-64}{(M+4b)^2-64}.
\]
For instance $(b,M)=(38,240)$ gives $(b^*,m^*)=(18,102400)$: the rows $5$ and $7$ of Table~\ref{tab:primed}.
\end{remark}

\subsection{The evaluation formula}
The next proposition reduces an evaluation at a point of case (R) to finitely many algebraic identities.
\begin{proposition}\label{prop:real}
Let $p,\ell\in\{3,5,7,13,17,19\}$, and assume
\begin{itemize}
\item[\textup{(R1)}] $\Phi_p(\alpha,\beta)=0$ and $\partial_a\Phi_p(\alpha,\beta)\ne0$;
\item[\textup{(R2)}] $\Phi_\ell(\alpha,\beta^*)=0$ and $\partial_a\Phi_\ell(\alpha,\beta^*)\ne0$.
\end{itemize}
Let $a'$, $a''$, $m$, $h_0$, $h_1$ be the quantities attached to the pair $(\alpha,\beta)$ and the degree $p$ by Lemmas~\ref{lem:simpleroot} and~\ref{lem:multipliers}, and let $h_0^*$ be the normalized multiplier $h_0$ attached in the same way to the pair $(\alpha,\beta^*)$ and the degree $\ell$. Put
\begin{equation}\label{eq:Lambda-real}
\Lambda=\frac{(h_0-h_0^*)\,a'}{\alpha}-\frac{1}{2Y(1+Y)} .
\end{equation}
Then:
\begin{itemize}
\item[\textup{(a)}] $\tau(\alpha)=p\,\tau(\beta)=\ell\,\tau(\beta^*)$ and $\tau(\beta)^2=\ell/(2p)$;
\item[\textup{(b)}] $\displaystyle\sqrt{\frac{\ell}{2p}}\,\Bigl(\beta(1-\beta)\Lambda\,\K^2+2(1-\beta)\,\K\G\Bigr)=\frac1\pi$;
\item[\textup{(c)}] for every cubic $W$, with $\vect\zeta(W)$ as in \eqref{eq:zeta},
\[
\mathcal S(W)=m\bigl(\chi_1\K^2+\chi_2\K\G+\chi_3\G^2\bigr),\qquad
\chi_1=\zeta_0+h_0\zeta_2,\quad \chi_2=\zeta_1+h_1\zeta_2+h_0\zeta_3,\quad \chi_3=h_1\zeta_3;
\]
\item[\textup{(d)}] if $\chi_3=0$ and $(\chi_1,\chi_2)=k\,\bigl(\beta(1-\beta)\Lambda,\ 2(1-\beta)\bigr)$ for a number $k$, then
\[
\mathcal S(W)=\frac{k}{\pi}\sqrt{\frac{2a'\beta(1-\beta)}{\ell\,\alpha(1-\alpha)}} ,
\]
the square root being positive.
\end{itemize}
\end{proposition}
\begin{proof}
(a) By Lemma~\ref{lem:simpleroot}, (R1) gives $\tau(\alpha)=p\tau(\beta)$ and (R2) gives $\tau(\alpha)=\ell\tau(\beta^*)$; the inequalities required there hold by \eqref{eq:betastar}. With $\tau(\beta^*)=1/(2\tau(\beta))$ this yields $p\tau(\beta)=\ell/(2\tau(\beta))$.

(b) For $b$ near $\beta$ define real-analytic functions by
\[
a(b)=\lambda(\ii p\,\tau(b)),\qquad \tilde c(b)=\lambda\bigl(\ii\tfrac p\ell\tau(b)\bigr),\qquad c(b)=\lambda\bigl(2\ii\tfrac p\ell\tau(b)\bigr).
\]
Then $\tau(a)=\ell\,\tau(\tilde c)$ and $\tau(c)=2\tau(\tilde c)$; by Lemma~\ref{lem:transf}(L) and the injectivity of $\tau$, $\tilde c=4\sqrt c/(1+\sqrt c)^2$ and $\K(\tilde c)=(1+\sqrt c)\K(c)$. Let $m_p(b)=\K(a(b))/\K(b)$ be the multiplier of degree $p$ and $m_\ell(\tilde c)=\K(a)/\K(\tilde c)$ the multiplier of degree $\ell$ of the branch through $(a,\tilde c)$. Then
\begin{equation}\label{eq:nu-real}
\K(c(b))=\nu(b)\K(b),\qquad \nu(b)=\frac{m_p(b)}{\bigl(1+\sqrt{c(b)}\bigr)\,m_\ell(\tilde c(b))}.
\end{equation}
At $b=\beta$ we have $a=\alpha$ and, by (a), $\tau(\tilde c)=\frac p\ell\tau(\beta)=\tau(\beta^*)$, so $\tilde c(\beta)=\beta^*$; then $\tau(c(\beta))=2\tau(\beta^*)=\tau(1-\beta)$ by \eqref{eq:betastar}, so $c(\beta)=1-\beta$, $\sqrt{c(\beta)}=Y$ and $\nu(\beta)=\K(1-\beta)/\K(\beta)=\tau(\beta)=\sqrt{\ell/(2p)}$. Differentiating $\tau(c(b))=\frac{2p}\ell\tau(b)$ with Lemma~\ref{lem:wronskian},
\[
c'(b)=\frac{2p}{\ell}\cdot\frac{c(1-c)\,\K(c)^2}{b(1-b)\,\K(b)^2}=\frac{2p}{\ell}\,\nu(b)^2\,\frac{c(1-c)}{b(1-b)},
\]
which equals $1$ at $b=\beta$, where $c(1-c)=\beta(1-\beta)$ and $\nu^2=\ell/(2p)$. The logarithmic derivative of \eqref{eq:nu-real} is
\[
\frac{\nu'}{\nu}=\frac{m_p'}{m_p}-\frac{m_\ell'(\tilde c)}{m_\ell(\tilde c)}\,\tilde c'-\frac{c'}{2\sqrt c\,(1+\sqrt c)} .
\]
By the remark after Lemma~\ref{lem:multipliers}, $m_p'/m_p=h_0a'/\alpha$ at $b=\beta$ and $m_\ell'/m_\ell=h_0^*a_\ell'/\alpha$ at $\tilde c=\beta^*$, where $a_\ell'=\dd a/\dd\tilde c$ on the branch of degree $\ell$. Since $a(b)$ is also the value of that branch at $\tilde c(b)$, $\tilde c'=a'/a_\ell'$. Hence $\nu'/\nu=\Lambda$ at $b=\beta$, and \eqref{eq:complement1} with $B=\beta$ is assertion (b).

(c) By \eqref{eq:h0h1}, $\K(\alpha)=m\K$ and $\G(\alpha)=m(h_0\K+h_1\G)$, so
\[
V=m\,\bigl(\K^2,\ \K\G,\ h_0\K^2+h_1\K\G,\ h_0\K\G+h_1\G^2\bigr)^t ,
\]
and (c) follows from \eqref{eq:zeta}.

(d) By (c) and (b), $\mathcal S(W)=mk\bigl(\beta(1-\beta)\Lambda\K^2+2(1-\beta)\K\G\bigr)=mk\sqrt{2p/\ell}/\pi$, and $m^2\cdot2p/\ell=2a'\beta(1-\beta)/(\ell\alpha(1-\alpha))$ by \eqref{eq:m2}.
\end{proof}
Since $h_1=\alpha/(a'\beta)\ne0$, the condition $\chi_3=0$ is equivalent to $\zeta_3(W)=0$: the coefficient of $\G(\alpha)\G(\beta)$ in $\mathcal S(W)$ vanishes.

\subsection{The fifteen rows}
For $4\le j\le18$ let $(p_j,\ell_j)$ and $j'$ be as in Table~\ref{tab:real}, and let $(X_j,Y_j)$ be the numbers of Table~\ref{tab:points} in Appendix~\ref{app:points}.
\begin{proposition}\label{prop:real-rows}
For each $j\in\{4,\dots,18\}$ the following holds.
\begin{itemize}
\item[\textup{(i)}] $(u_j,\kappa_j)$ satisfies the hypotheses of case \textup{(R)}, the corresponding point is $(X_j,Y_j)$, and the involution \eqref{eq:iota-general} maps $(u_j,\kappa_j)$ to $(u_{j'},\kappa_{j'})$.
\item[\textup{(ii)}] $\Phi_{p_j}(\alpha_j,\beta_j)=0$ and $\partial_a\Phi_{p_j}(\alpha_j,\beta_j)\ne0$.
\item[\textup{(iii)}] With $p=p_j$, $\ell=\ell_j$ in Proposition~\ref{prop:real}, both cubics $W=W_j$ and $W=A_j+B_jt$ satisfy the hypothesis of part \textup{(d)}, with numbers $k=k_j'$ and $k=k_j$ in $\Q(\sqrt2,\sqrt{p_j},\sqrt{\ell_j})$ such that
\[
k_j'<0<k_j,\qquad \frac{2a'\beta_j(1-\beta_j)}{\ell_j\,\alpha_j(1-\alpha_j)}\,k_j'^2=C_j'^2,\qquad
\frac{2a'\beta_j(1-\beta_j)}{\ell_j\,\alpha_j(1-\alpha_j)}\,k_j^2=C_j^2 .
\]
\end{itemize}
\end{proposition}
\begin{proof}
The first assertion of (i) is checked in Section~\ref{s:proofs} for all rows, and the last one is an identity between rational numbers. For the second, the numbers $w=(1-XY)/(1+XY)$, $\xi=\frac12(X+Y)(1+w)$, $r=\frac12(X-Y)(1+w)$ formed from $(X,Y)=(X_j,Y_j)$ are positive and satisfy $r^2=u_j$, $w^2+\xi^2=1+u_j$ and $(\xi^2-w^2)^2=\Dl(u_j)$ with $\xi^2>w^2$; by \eqref{eq:XYsym} they are the roots of \eqref{eq:inverseXY}. By (i) and Lemma~\ref{lem:landen-inv}, $X_{j'}=X_j$ and $\beta_{j'}=\beta_j^*$, so hypothesis (R2) for row $j$, with $\ell=\ell_j=p_{j'}$, is assertion (ii) for row $j'$. The remaining statements are equalities and inequalities between explicit elements of $\Q(\sqrt2,\sqrt{p_j},\sqrt{\ell_j})$, obtained from $X_j$, $Y_j$ by rational operations: the matrix $C$ of \eqref{eq:Crows}, the weights $W_j$ of Corollary~\ref{cor:cubic}, the derivatives \eqref{eq:jets} and the quantities \eqref{eq:hdef}, \eqref{eq:Lambda-real}. They are verified in exact arithmetic by the program \texttt{direct\_values.py} described in Section~\ref{scode}; signs are decided by rational enclosures of the square roots. Remark~\ref{ex:IV4} displays every step for $j=4$.
\end{proof}

\begin{remark}[The row $j=4$ in full]\label{ex:IV4}
Here $(b,c,m)=(10,1,9216)$, $u=\frac16$, $\kappa=\frac{13}{12}$, $\Dl=\frac23$ and $s=\frac5{12}$, so that \eqref{eq:iota-general} gives $(u^*,\kappa^*)=(u,\kappa)$: the row is its own partner, and $p=\ell=3$. The point is
\[
X=(7+4\sqrt3)(5\sqrt2-7)=-49+35\sqrt2-28\sqrt3+20\sqrt6,\qquad Y=\sqrt2-1,
\]
and $\beta=2\sqrt2-2=4Y/(1+Y)^2=\beta^*$, $\alpha=-9602+6790\sqrt2-5544\sqrt3+3920\sqrt6\approx0.0202$. One checks $\Phi_3(\alpha,\beta)=0$ with \eqref{eq:Phi3}, and \eqref{eq:jets}, \eqref{eq:hdef}, \eqref{eq:m2} give
\begin{align*}
a'&=\tfrac{16309}{3}-3844\sqrt2+\tfrac{9416}{3}\sqrt3-\tfrac{6658}{3}\sqrt6, &
a''&=-\tfrac{18410}{9}+\tfrac{13025}{9}\sqrt2-1181\sqrt3+\tfrac{7520}{9}\sqrt6,\\
h_0&=147+104\sqrt2-85\sqrt3-60\sqrt6, &
h_1&=603+426\sqrt2-348\sqrt3-246\sqrt6,
\end{align*}
and $m=\frac13(1-\sqrt2+\sqrt6)$. Since $h_0^*=h_0$, \eqref{eq:Lambda-real} reduces to $\Lambda=-1/(2Y(1+Y))=-\frac14(2+\sqrt2)$, and the row of Proposition~\ref{prop:real}(b) is
\[
\bigl(\beta(1-\beta)\Lambda,\ 2(1-\beta)\bigr)=\bigl(2-\tfrac32\sqrt2,\ 6-4\sqrt2\bigr),\qquad \tau(\beta)^2=\tfrac12 .
\]
For the primed weight $W_4$ of \eqref{eq:fourW} and for $W=1+8t$ one finds $\zeta_3=0$ and
\begin{align*}
(\chi_1,\chi_2)(W_4)&=\bigl(580-410\sqrt2+340\sqrt3-240\sqrt6,\ 1640-1160\sqrt2+960\sqrt3-680\sqrt6\bigr),\\
(\chi_1,\chi_2)(1+8t)&=\bigl(-290+205\sqrt2-170\sqrt3+120\sqrt6,\ -820+580\sqrt2-480\sqrt3+340\sqrt6\bigr).
\end{align*}
These rows are $k'$ and $k$ times the row $\bigl(2-\tfrac32\sqrt2,\ 6-4\sqrt2\bigr)$, with $k'=20(7-5\sqrt2+4\sqrt3-3\sqrt6)$ and $k=-\frac12k'$. Now $(1-\sqrt2+\sqrt6)(7-5\sqrt2+4\sqrt3-3\sqrt6)=-1$, so $mk'=-\frac{20}{3}$, and Proposition~\ref{prop:real} gives
\[
\mathcal S(W_4)=\frac{mk'}{\pi\,\tau(\beta)}=-\frac{20\sqrt2}{3\pi},\qquad \mathcal S(1+8t)=\frac{10\sqrt2}{3\pi}.
\]
These are \eqref{eq:IV4} and the series (IV4) proved in \cite[(31)]{WZ}.
\end{remark}

\section{The rows on the unit circle}\label{s:unit}
Throughout this section $(u,\kappa)$ satisfies the hypotheses of case (U) of Lemma~\ref{lem:continuation} and $(X,Y)$ is the corresponding point, so that $|X|=|Y|=1$ and $\Rea X,\Rea Y>0$. By Lemma~\ref{lem:transf}(D) the numbers
\[
\ah=-\frac{(1-X)^2}{4X},\qquad \bh=-\frac{(1-Y)^2}{4Y}
\]
lie in $[0,\frac12)$. We write $\K=\K(\bh)$, $\G=\G(\bh)$, and
\[
A_X=\frac{1-X^2}{4X^2},\qquad B_X=\frac{(1+X)^2}{2X^2},\qquad
A_Y=\frac{1-Y^2}{4Y^2},\qquad B_Y=\frac{(1+Y)^2}{2Y^2}.
\]
The rows $j=1,2,3,21$ are of this kind. The square root $(XY)^{1/2}$ denotes the product of the principal values $X^{1/2}Y^{1/2}$; its real part is positive.

\subsection{The evaluation formula}
The statement is parallel to Proposition~\ref{prop:real}; the second relation now links $\ah$ with the complement $1-\bh$ directly.
\begin{proposition}\label{prop:unit}
Let $p,n\in\{3,5,7,13,17,19\}$ and assume $0<\ah<\bh$ and
\begin{itemize}
\item[\textup{(U1)}] $\Phi_p(\ah,\bh)=0$ and $\partial_a\Phi_p(\ah,\bh)\ne0$;
\item[\textup{(U2)}] $\Phi_n(\ah,1-\bh)=0$ and $\partial_a\Phi_n(\ah,1-\bh)\ne0$.
\end{itemize}
Let $a'$, $a''$, $m$, $h_0$, $h_1$ be attached to the pair $(\ah,\bh)$ and the degree $p$, and let $h_0^\dagger$ be the normalized multiplier $h_0$ attached to the pair $(\ah,1-\bh)$ and the degree $n$. Put $\Lambda=(h_0-h_0^\dagger)a'/\ah$. Then:
\begin{itemize}
\item[\textup{(a)}] $\tau(\ah)=p\,\tau(\bh)=n\,\tau(1-\bh)$ and $\tau(\bh)^2=n/p$;
\item[\textup{(b)}] $\displaystyle\sqrt{\frac np}\,\Bigl(\bh(1-\bh)\Lambda\,\K^2+2(1-\bh)\,\K\G\Bigr)=\frac1\pi$;
\item[\textup{(c)}] for every cubic $W$, with $\vect\zeta=\vect\zeta(W)$,
\[
\mathcal S(W)=\frac{m}{(XY)^{1/2}}\bigl(\chi_1\K^2+\chi_2\K\G+\chi_3\G^2\bigr),
\]
where $\chi_1=s_0+h_0s_2$, $\chi_2=s_1+h_1s_2+h_0s_3$, $\chi_3=h_1s_3$ and
\begin{gather*}
s_0=\zeta_0+A_Y\zeta_1+A_X\zeta_2+A_XA_Y\zeta_3,\qquad s_3=B_XB_Y\zeta_3,\\
s_1=B_Y(\zeta_1+A_X\zeta_3),\qquad s_2=B_X(\zeta_2+A_Y\zeta_3);
\end{gather*}
\item[\textup{(d)}] if $\chi_3=0$ and $(\chi_1,\chi_2)=k\,\bigl(\bh(1-\bh)\Lambda,\ 2(1-\bh)\bigr)$ for a complex number $k$, then
\[
\mathcal S(W)=\frac{k}{(XY)^{1/2}\,\pi}\sqrt{\frac{a'\,\bh(1-\bh)}{n\,\ah(1-\ah)}},
\]
with the positive square root. If $W$ has real coefficients, then $k(XY)^{-1/2}$ is real and $\mathcal S(W)$ has the sign of $\Rea k$.
\end{itemize}
\end{proposition}
\begin{proof}
(a) Both $\ah$ and $\bh$ are smaller than $\frac12$, so $0<\ah<1-\bh<1$, and Lemma~\ref{lem:simpleroot} applies to (U1) and (U2). From $p\tau(\bh)=n\tau(1-\bh)=n/\tau(\bh)$ we get $\tau(\bh)^2=n/p$.

(b) For $b$ near $\bh$ put $a(b)=\lambda(\ii p\tau(b))$ and $c(b)=\lambda(\ii\frac pn\tau(b))$, so that $\tau(a)=n\tau(c)$. With the multipliers $m_p(b)=\K(a)/\K(b)$ and $m_n(c)=\K(a)/\K(c)$ of the two branches,
\[
\K(c(b))=\nu(b)\K(b),\qquad \nu(b)=\frac{m_p(b)}{m_n(c(b))}.
\]
At $b=\bh$, $\tau(c)=\frac pn\tau(\bh)=\tau(1-\bh)$ by (a), hence $c(\bh)=1-\bh$ and $\nu(\bh)=\tau(\bh)=\sqrt{n/p}$. Differentiating $\tau(c(b))=\frac pn\tau(b)$ with Lemma~\ref{lem:wronskian}, as in the proof of Proposition~\ref{prop:real},
\[
c'(b)=\frac pn\cdot\frac{c(1-c)\,\K(c)^2}{b(1-b)\,\K(b)^2}=\frac pn\,\nu(b)^2\,\frac{c(1-c)}{b(1-b)},
\]
which equals $1$ at $b=\bh$, where $c(1-c)=\bh(1-\bh)$ and $\nu^2=n/p$. Further
\[
\frac{\nu'}{\nu}=\frac{m_p'}{m_p}-\frac{m_n'(c)}{m_n(c)}\,c'=\frac{h_0a'}{\ah}-\frac{h_0^\dagger a_n'}{\ah},\qquad a_n'=\frac{\dd a}{\dd c}=\frac{a'}{c'}=a' .
\]
Thus $\nu'/\nu=\Lambda$, and \eqref{eq:complement1} with $B=\bh$ gives (b).

(c) By Lemma~\ref{lem:transf}(D), applied to $x=X$ and to $x=Y$,
\begin{align*}
\K(\alpha)&=X^{-1/2}\K(\ah), & \G(\alpha)&=X^{-1/2}\bigl(A_X\K(\ah)+B_X\G(\ah)\bigr),\\
\K(\beta)&=Y^{-1/2}\K, & \G(\beta)&=Y^{-1/2}\bigl(A_Y\K+B_Y\G\bigr).
\end{align*}
Hence $(XY)^{1/2}\,\vect\zeta V=s_0\K(\ah)\K+s_1\K(\ah)\G+s_2\G(\ah)\K+s_3\G(\ah)\G$, and inserting $\K(\ah)=m\K$, $\G(\ah)=m(h_0\K+h_1\G)$ from \eqref{eq:h0h1} gives (c).

(d) By (c) and (b), $\mathcal S(W)=(XY)^{-1/2}mk\sqrt{p/n}/\pi$, and $m^2p/n=a'\bh(1-\bh)/(n\ah(1-\ah))$ by \eqref{eq:m2}. If $W$ is real, then $\mathcal S(W)$ is real, so $k(XY)^{-1/2}$ is real, and $\Rea k=k(XY)^{-1/2}\,\Rea(XY)^{1/2}$ has the sign of $k(XY)^{-1/2}$.
\end{proof}

For the row $j=2$ the second degree is $9$, which is not prime. Hypothesis (U2) is then replaced by a chain of two cubic relations.
\begin{proposition}\label{prop:unit9}
Assume $0<\ah<\bh$, \textup{(U1)}, and
\begin{itemize}
\item[\textup{(U2$'$)}] there are $t_1,t_2\in(0,1)$ with $a_3(t_1)=\ah$, $b_3(t_1)=a_3(t_2)$ and $b_3(t_2)=1-\bh$, in the notation of Lemma~\ref{lem:cubic}.
\end{itemize}
Then the assertions of Proposition~\ref{prop:unit} hold with $n=9$ and
\begin{equation}\label{eq:Lambda9}
\Lambda=\frac{h_0a'}{\ah}+\frac{2t_1'}{1+2t_1}+\frac{2t_2'}{1+2t_2},\qquad
t_1'=\frac{a'}{\dot a_3(t_1)},\qquad t_2'=\frac{\dot b_3(t_1)\,t_1'}{\dot a_3(t_2)},
\end{equation}
where the dot denotes the derivative with respect to $t$. Moreover $\dot b_3(t_2)\,t_2'=1$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:cubic}, with $\varepsilon=b_3(t_1)=a_3(t_2)$, one has $\tau(\ah)=3\tau(\varepsilon)=9\tau(1-\bh)$, which with (U1) gives (a). For $b$ near $\bh$ let $a(b)=\lambda(\ii p\tau(b))$, and let $t_1(b)$, $t_2(b)$ be the analytic functions with $t_i(\bh)=t_i$ determined by $a_3(t_1(b))=a(b)$ and $a_3(t_2(b))=b_3(t_1(b))$; they exist because $\dot a_3>0$ on $(0,1)$. Put $c(b)=b_3(t_2(b))$. By Lemma~\ref{lem:cubic}, $\tau(c)=\frac19\tau(a)=\frac p9\tau(b)$ and, by the last statement of that lemma applied to $t_2(b)$ and to $t_1(b)$,
\[
\K(c)=(1+2t_2)\,\K\bigl(a_3(t_2)\bigr)=(1+2t_2)\,\K\bigl(b_3(t_1)\bigr)=(1+2t_2)(1+2t_1)\,\K(a),
\]
so that, with the multiplier $m_p(b)=\K(a(b))/\K(b)$,
\[
\K(c(b))=\nu(b)\K(b),\qquad \nu(b)=(1+2t_1(b))(1+2t_2(b))\,m_p(b).
\]
At $b=\bh$ we get $\tau(c)=\frac p9\tau(\bh)=\tau(1-\bh)$ by (a), hence $c=1-\bh$ and $\nu=\tau(\bh)=3/\sqrt p$. Differentiating $\tau(c(b))=\frac p9\tau(b)$ with Lemma~\ref{lem:wronskian} gives, as in the proof of Proposition~\ref{prop:unit}\,(b),
\[
c'(b)=\frac p9\,\nu(b)^2\,\frac{c(1-c)}{b(1-b)},
\]
which equals $1$ at $b=\bh$, where $c(1-c)=\bh(1-\bh)$ and $\nu^2=9/p$; this is the last assertion, since $c'=\dot b_3(t_2)t_2'$. Differentiating the two defining relations $a_3(t_1(b))=a(b)$ and $a_3(t_2(b))=b_3(t_1(b))$ gives $\dot a_3(t_1)t_1'=a'$ and $\dot a_3(t_2)t_2'=\dot b_3(t_1)t_1'$, which are the formulas for $t_1'$ and $t_2'$ in \eqref{eq:Lambda9}. The logarithmic derivative of $\nu$ is
\[
\frac{\nu'}{\nu}=\frac{2t_1'}{1+2t_1}+\frac{2t_2'}{1+2t_2}+\frac{m_p'}{m_p}=\frac{2t_1'}{1+2t_1}+\frac{2t_2'}{1+2t_2}+\frac{h_0a'}{\ah},
\]
by the remark after Lemma~\ref{lem:multipliers}; this is the number $\Lambda$ of \eqref{eq:Lambda9}. Hence \eqref{eq:complement1} with $B=\bh$ and $\nu=\sqrt{9/p}$ gives assertion (b) of Proposition~\ref{prop:unit} with $n=9$. The proofs of assertions (c) and (d) of that proposition use only assertion (b), Lemma~\ref{lem:transf}(D), and the relations \eqref{eq:h0h1} and \eqref{eq:m2} of the pair $(\ah,\bh)$ of degree $p$; the hypothesis (U2) does not enter them. They therefore hold here as well, with $n=9$.
\end{proof}

\subsection{The four rows}
The points are given by \eqref{eq:circleXY} in terms of $\xi$, $v$ and $\sqrt{-u}$, which are listed in Table~\ref{tab:unit}. For $j=2,3,21$ they lie in a quadratic extension $\Q(\sqrt{p_j},\sqrt{n_j'},\omega_j)$ of a biquadratic field, where $\omega_j>0$ and $\omega_j^2$ is the number in the fourth column; here $n_2'=3$ and $n_j'=n_j$ otherwise.
\begin{table}[ht]
\centering\small
\caption{The rows on the unit circle. The point is $X=(\xi+\ii\sqrt{-u})/(1+\ii v)$, $Y=(\xi-\ii\sqrt{-u})/(1+\ii v)$.}\label{tab:unit}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}rlllllrr@{}}\toprule
$j$ & $-u_j$ & $\sqrt{\Dl(u_j)}$ & $\omega_j^2$ & $\xi$ & $v$ & $p_j$ & $n_j$\\\midrule
1 & $5/16$ & $65/48$ & $1$ & $\tfrac{7}{12}\sqrt{3}$ & $\tfrac{1}{3}\sqrt{3}$ & $3$ & $5$\\
2 & $4/15$ & $17\sqrt{5}/30$ & $\tfrac{1}{2}+\tfrac{1}{2}\sqrt{5}$ & $\bigl(\tfrac{5}{12}\sqrt{3}+\tfrac{1}{60}\sqrt{15}\bigr)\omega$ & $\bigl(-\tfrac{1}{4}\sqrt{3}+\tfrac{13}{60}\sqrt{15}\bigr)\omega$ & $5$ & $9$\\
3 & $1/20$ & $41\sqrt{85}/360$ & $\tfrac{9}{2}+\tfrac{1}{2}\sqrt{85}$ & $\bigl(\tfrac{9}{40}\sqrt{5}-\tfrac{1}{24}\sqrt{17}\bigr)\omega$ & $\bigl(-\tfrac{79}{120}\sqrt{5}+\tfrac{3}{8}\sqrt{17}\bigr)\omega$ & $5$ & $17$\\
21 & $175/1849$ & $765\sqrt{7}/1849$ & $9+\tfrac{7}{2}\sqrt{7}$ & $\bigl(\tfrac{18}{43}-\tfrac{3}{43}\sqrt{7}\bigr)\omega$ & $\bigl(-\tfrac{177}{817}\sqrt{19}+\tfrac{72}{817}\sqrt{133}\bigr)\omega$ & $7$ & $19$\\
\bottomrule
\end{tabular}
\end{table}
\begin{proposition}\label{prop:unit-rows}
For each $j\in\{1,2,3,21\}$ the following holds.
\begin{itemize}
\item[\textup{(i)}] $(u_j,\kappa_j)$ satisfies the hypotheses of case \textup{(U)}, and the numbers $\xi$, $v$ of Table~\ref{tab:unit} are the positive roots of \eqref{eq:inverseXY} and \eqref{eq:circleXY}.
\item[\textup{(ii)}] $0<\ah_j<\bh_j$, and \textup{(U1)} holds with $p=p_j$.
\item[\textup{(iii)}] For $j\in\{1,3,21\}$, \textup{(U2)} holds with $n=n_j$. For $j=2$, \textup{(U2$'$)} holds, with
\[
b_3(t_1)=a_3(t_2)=\tfrac12-\tfrac12(3-\sqrt5)\,\omega_2 .
\]
\item[\textup{(iv)}] Both cubics $W=W_j$ and $W=A_j+B_jt$ satisfy the hypothesis of part \textup{(d)} of Proposition~\ref{prop:unit}, with numbers $k=k_j'$, $k=k_j$ such that
\[
\Rea k_j'<0<\Rea k_j,\qquad \frac{a'\,\bh_j(1-\bh_j)}{n_j\,\ah_j(1-\ah_j)}\cdot\frac{k_j'^2}{X_jY_j}=C_j'^2,\qquad
\frac{a'\,\bh_j(1-\bh_j)}{n_j\,\ah_j(1-\ah_j)}\cdot\frac{k_j^2}{X_jY_j}=C_j^2 .
\]
\end{itemize}
\end{proposition}
\begin{proof}
As for Proposition~\ref{prop:real-rows}: the statements are equalities and inequalities in the field $\Q(\sqrt{p_j},\sqrt{n_j'},\omega_j,\ii)$, verified in exact arithmetic by \texttt{direct\_values.py}. In (i) one checks $\xi,v>0$, $(2\xi^2-1-u_j)^2=\Dl(u_j)$ with $2\xi^2-1-u_j>0$, and $v^2=\xi^2-1-u_j$. Remark~\ref{ex:IV1} displays the steps for $j=1$.
\end{proof}

\begin{remark}[The row $j=1$ in full]\label{ex:IV1}
Here $(b,c,m)=(7,1,-2304)$, $u=-\frac5{16}$, $\kappa=\frac{53}{45}$, $\Dl=(\frac{65}{48})^2$, hence $\xi^2=\frac{49}{48}$, $v^2=\frac13$ and
\[
X=\frac{7\sqrt3+\sqrt{15}}{16}+\ii\,\frac{3\sqrt5-7}{16},\qquad
Y=\frac{7\sqrt3-\sqrt{15}}{16}-\ii\,\frac{3\sqrt5+7}{16},\qquad XY=\frac{1-\ii\sqrt3}{2}.
\]
The descended moduli are $\ah=\frac12(1-\Rea X)=\frac12-\frac{1}{32}(7\sqrt3+\sqrt{15})\approx8.3\cdot10^{-5}$ and $\bh=\frac12-\frac1{32}(7\sqrt3-\sqrt{15})\approx0.2421$. One checks $\Phi_3(\ah,\bh)=0$ and $\Phi_5(\ah,1-\bh)=0$ at simple roots, so $\tau(\ah)=3\tau(\bh)=5\tau(1-\bh)$ and $\tau(\bh)^2=\frac53$. From \eqref{eq:jets}, \eqref{eq:hdef} and \eqref{eq:m2},
\begin{align*}
a'&=\tfrac12(843-377\sqrt5), & m^2&=\tfrac12+\tfrac16\sqrt5,\\
h_0&=67-\tfrac{116}{3}\sqrt3+30\sqrt5-\tfrac{52}{3}\sqrt{15}, & h_1&=279-160\sqrt3+124\sqrt5-72\sqrt{15},\\
h_0^\dagger&=180-104\sqrt3+\tfrac{402}{5}\sqrt5-\tfrac{232}{5}\sqrt{15}, & \Lambda&=\tfrac{856}{3}\sqrt3-\tfrac{1912}{15}\sqrt{15},
\end{align*}
and the derivative $\dd a/\dd c$ on the branch of degree $5$ through $(\ah,1-\bh)$ equals $a'$, as it must. The row of Proposition~\ref{prop:unit}(b) is $\bigl(\tfrac{5}{96}\sqrt3+\tfrac1{480}\sqrt{15},\ 1+\tfrac7{16}\sqrt3-\tfrac1{16}\sqrt{15}\bigr)$. For the weight $W_1$ of \eqref{eq:fourW} and for $W=5+26t$ one finds $\chi_3=0$ and the hypothesis of (d) with
\[
k'=\tfrac{76}{3}\bigl((\sqrt{15}-5\sqrt3)+\ii(5-\sqrt5)\bigr),\qquad k=-\tfrac{9}{95}\,k' .
\]
Since $(XY)^{1/2}=\frac12(\sqrt3-\ii)$, we get $k'(XY)^{-1/2}=-\frac{152}{3}(5-\sqrt5)$; and $m\sqrt{p/n}=\sqrt{(3+\sqrt5)/10}=(\sqrt5+1)/(2\sqrt5)$. Therefore
\[
\mathcal S(W_1)=-\frac{152}{3}\cdot\frac{(5-\sqrt5)(\sqrt5+1)}{2\sqrt5}\cdot\frac1\pi=-\frac{304}{3\pi},\qquad
\mathcal S(5+26t)=\frac{48}{5\pi},
\]
which are \eqref{eq:IV1} and (IV1).
\end{remark}

\section{The rows with \texorpdfstring{$c<0$}{c<0}}\label{s:neg}
Throughout this section $(u,\kappa)$ satisfies the hypotheses of case (N) of Lemma~\ref{lem:continuation} and $(X,Y)$ is the corresponding point, so that $X>1>Y>0$, $\alpha<0$ and $0<\beta<1$. We write $\K=\K(\beta)$, $\G=\G(\beta)$. In the two rows $j=19,20$ the modulus obtained from $\alpha$ by Pfaff's transformation is the complement of $\beta$, and a single modular relation suffices.

\begin{proposition}\label{prop:neg}
Assume $X^2(1-Y^2)=1$, put $\gamma=1-\beta=Y^2$, and let $p\in\{3,5,7,13,17,19\}$ be such that $\gamma<\beta$ and
\begin{itemize}
\item[\textup{(N1)}] $\Phi_p(\gamma,\beta)=0$ and $\partial_a\Phi_p(\gamma,\beta)\ne0$.
\end{itemize}
Let $a'$, $a''$, $h_0$, $h_1$ be attached to the pair $(\gamma,\beta)$ and the degree $p$. Then:
\begin{itemize}
\item[\textup{(a)}] $\tau(\gamma)=p\,\tau(\beta)$, $\tau(\beta)^2=1/p$ and $a'=1$;
\item[\textup{(b)}] with $\mu=p^{-1/2}$ and $\mu'=\mu h_0/\gamma$,
\[
\beta(1-\beta)\mu'\,\K^2+2(1-\beta)\mu\,\K\G=\frac1\pi ;
\]
\item[\textup{(c)}] $\K(\alpha)=\mathrm m\,\K$ and $\G(\alpha)=g_0\K+g_1\G$, where
\[
\mathrm m=\sqrt\beta\,\mu,\qquad g_0=\sqrt\beta\,\gamma\bigl(\beta\mu'-\tfrac12\mu\bigr),\qquad g_1=\sqrt\beta\,\gamma\mu ,
\]
and for every cubic $W$, with $\vect\zeta=\vect\zeta(W)$,
\[
\mathcal S(W)=\chi_1\K^2+\chi_2\K\G+\chi_3\G^2,\qquad
\chi_1=\mathrm m\zeta_0+g_0\zeta_2,\quad \chi_2=\mathrm m\zeta_1+g_1\zeta_2+g_0\zeta_3,\quad \chi_3=g_1\zeta_3;
\]
\item[\textup{(d)}] if $\chi_3=0$ and $(\chi_1,\chi_2)=k\,\bigl(\beta(1-\beta)\mu',\ 2(1-\beta)\mu\bigr)$, then $\mathcal S(W)=k/\pi$.
\end{itemize}
\end{proposition}
\begin{proof}
(a) Lemma~\ref{lem:simpleroot} gives $\tau(\gamma)=p\tau(\beta)$, and $\tau(\gamma)=\tau(1-\beta)=1/\tau(\beta)$. Let $a(b)=\lambda(\ii p\tau(b))$ and $\mu(b)=\K(a(b))/\K(b)$ be the branch and its multiplier, so that $a(\beta)=\gamma$ and $\mu(\beta)=\K(1-\beta)/\K(\beta)=\tau(\beta)=p^{-1/2}$. By \eqref{eq:m2}, $a'=p\mu^2\gamma(1-\gamma)/(\beta(1-\beta))=1$ at $b=\beta$, because $\gamma(1-\gamma)=\beta(1-\beta)$.

(b) Lemma~\ref{lem:complement} applies with $c(b)=a(b)$, $\nu=\mu$ and $c'(\beta)=1$; by the remark after Lemma~\ref{lem:multipliers}, $\mu'=\mu h_0a'/\gamma=\mu h_0/\gamma$.

(c) Since $X^{-2}=\beta$, Lemma~\ref{lem:transf}(P) with $x=X$ reads $\K(\alpha)=\sqrt\beta\,\K(\gamma)$ and $\G(\alpha)=\sqrt\beta\bigl(-\frac12\gamma\K(\gamma)+\beta\G(\gamma)\bigr)$. Differentiating $\K(a(b))=\mu(b)\K(b)$ at $b=\beta$ with $a'=1$ gives $\G(\gamma)=\gamma(\mu'\K+\mu\G/\beta)$, and $\K(\gamma)=\mu\K$. Inserting these two values into the formulas for $\K(\alpha)$ and $\G(\alpha)$ gives $\K(\alpha)=\sqrt\beta\,\mu\,\K$ and $\G(\alpha)=\sqrt\beta\,\gamma\bigl((\beta\mu'-\tfrac12\mu)\K+\mu\,\G\bigr)$, which are the three constants; the formula for $\mathcal S(W)$ follows from \eqref{eq:zeta}.

(d) By (c) and the hypothesis, $\mathcal S(W)=k\bigl(\beta(1-\beta)\mu'\,\K^2+2(1-\beta)\mu\,\K\G\bigr)$, which is $k/\pi$ by (b).
\end{proof}

\begin{proposition}\label{prop:neg-rows}
For $j=19$ and $j=20$ the hypotheses of Proposition~\ref{prop:neg} hold with $p=3$ and $p=7$ respectively, and the data are those of Table~\ref{tab:neg}. Both cubics $W=W_j$ and $W=A_j+B_jt$ satisfy the hypothesis of part \textup{(d)}, with $k=C_j'$ and $k=C_j$ respectively.
\end{proposition}
\begin{table}[ht]
\centering\small
\caption{The rows with $c<0$. The last three lines give the row $L=(\beta(1-\beta)\mu',\,2(1-\beta)\mu)$ of Proposition~\ref{prop:neg}\textup{(b)} and the rows $(\chi_1,\chi_2)$ of the two weights.}\label{tab:neg}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lll@{}}\toprule
 & $j=19$ & $j=20$\\\midrule
$(u,\kappa)$ & $(\tfrac38,\tfrac{23}{27})$ & $(\tfrac{25}{32},\tfrac{2021}{2025})$\\[2pt]
$X,\ Y$ & $\sqrt6-\sqrt2,\ \ \tfrac14(\sqrt6-\sqrt2)$ & $6\sqrt2-2\sqrt{14},\ \ \tfrac18(3\sqrt2-\sqrt{14})$\\[2pt]
$\beta,\ \gamma$ & $\tfrac14(2\pm\sqrt3)$ & $\tfrac1{16}(8\pm3\sqrt7)$\\[2pt]
$a''$ & $\tfrac{40}{3}\sqrt3$ & $\tfrac{1184}{7}\sqrt7$\\[2pt]
$h_0,\ h_1$ & $1-\tfrac23\sqrt3,\ \ 7-4\sqrt3$ & $15-\tfrac{40}{7}\sqrt7,\ \ 127-48\sqrt7$\\[2pt]
$\mu,\ \mu'$ & $\tfrac13\sqrt3,\ \ -\tfrac43$ & $\tfrac17\sqrt7,\ \ -\tfrac{80}{7}$\\[2pt]
$\mathrm m$ & $\tfrac14\sqrt2+\tfrac1{12}\sqrt6$ & $\tfrac18\sqrt2+\tfrac3{56}\sqrt{14}$\\[2pt]
$g_0$ & $-\tfrac5{96}\sqrt2-\tfrac1{96}\sqrt6$ & $-\tfrac{23}{1792}\sqrt2-\tfrac{13}{1792}\sqrt{14}$\\[2pt]
$g_1$ & $\tfrac1{16}\sqrt2-\tfrac1{48}\sqrt6$ & $-\tfrac1{128}\sqrt2+\tfrac3{896}\sqrt{14}$\\[2pt]
$L$ & $\bigl(-\tfrac1{12},\ -\tfrac12+\tfrac13\sqrt3\bigr)$ & $\bigl(-\tfrac5{112},\ -\tfrac38+\tfrac17\sqrt7\bigr)$\\[2pt]
$(\chi_1,\chi_2)(W_j)$ & $\bigl(\tfrac73\sqrt6,\ 14\sqrt6-28\sqrt2\bigr)=-28\sqrt6\,L$ & $\bigl(\tfrac{465}{14}\sqrt2,\ 279\sqrt2-\tfrac{744}{7}\sqrt{14}\bigr)=-744\sqrt2\,L$\\[2pt]
$(\chi_1,\chi_2)(A_j+B_jt)$ & $\bigl(-\sqrt6,\ 12\sqrt2-6\sqrt6\bigr)=12\sqrt6\,L$ & $\bigl(-\tfrac{90}{7}\sqrt2,\ \tfrac{288}{7}\sqrt{14}-108\sqrt2\bigr)=288\sqrt2\,L$\\\bottomrule
\end{tabular}
\end{table}
\begin{proof}
For $j=19$: $\Dl(\frac38)=(\frac{17}{24})^2$, so $w^2=\frac13$, $\xi^2=\frac{25}{24}$, $r^2=\frac38$, and \eqref{eq:inverseXY} gives $X=4/(\sqrt2(\sqrt3+1))=\sqrt6-\sqrt2$ and $Y=X/4$. Thus $X^2=8-4\sqrt3$, $\beta=1-Y^2=\frac14(2+\sqrt3)=X^{-2}$ and $\gamma=\frac14(2-\sqrt3)$, with $\gamma\beta=\frac1{16}$. For $j=20$: $\Dl(\frac{25}{32})=(\frac{65}{288})^2$, so $w^2=\frac79$, $\xi^2=\frac{289}{288}$, $r^2=\frac{25}{32}$, and in the same way $X=8/(\sqrt2(3+\sqrt7))=6\sqrt2-2\sqrt{14}$, $Y=X/16$, $\beta=\frac1{16}(8+3\sqrt7)=X^{-2}$, $\gamma\beta=\frac1{256}$. Substitution in \eqref{eq:Phi3} and in $\Phi_7$ gives (N1), and \eqref{eq:jets}, \eqref{eq:hdef} give $a'=1$ and the tabulated $a''$, $h_0$, $h_1$. The remaining entries are computed from the formulas of Proposition~\ref{prop:neg} and from $\vect\zeta(W)$; in both rows $\zeta_3(W)=0$ for the two weights. All these computations take place in $\Q(\sqrt2,\sqrt3)$ and $\Q(\sqrt2,\sqrt7)$ and are reproduced by \texttt{direct\_values.py}.
\end{proof}

\section{Proofs of the main theorems and consequences}\label{s:proofs}
The results of Sections~\ref{s:transfer}--\ref{s:neg} are now assembled. The same computations yield a cubic null relation at each of the twenty-one points and exact formulas for the truncated sums.

\subsection{The hypotheses at the twenty-one points}
For $1\le j\le18$ one has $c_j=1$ and $b_j\ge7$, hence $\delta_j=b_j^2-4>0$ and $\kappa_j=(b_j^2+4)/(b_j^2-4)\in(1,2)$. By Lemma~\ref{lem:convergence} the left-hand side of \eqref{eq:convergence} at $z_0=1/m_j$ equals $|u_j|/\varrho_{\kappa_j}$ and is smaller than $1$. For $4\le j\le18$, where $m_j>0$, this gives $0<u_j<\varrho_{\kappa_j}$: case (R) of Lemma~\ref{lem:continuation}. For $j=1,2,3$, where $m_j<0$, it gives $-u_j<\varrho_{\kappa_j}$, and $-u_j\in\{\frac5{16},\frac4{15},\frac1{20}\}$ by Table~\ref{tab:unprimed}: case (U). For $j=21$, $(b,c,m)=(9918,-19,-16629048064)$, so $\kappa_{21}=\frac{647149}{647150}\in(0,1)$, $\varrho_{\kappa_{21}}=1$ and $-u_{21}=\frac{175}{1849}$: case (U). For $j=19,20$ one has $|\kappa_j|<1$ and $0<u_j<1$: case (N). In all rows $u_j\ne1$ and $z_0=1/m_j$ lies in the disc of convergence, so Corollary~\ref{cor:cubic} applies: with the notation \eqref{eq:zeta},
\begin{equation}\label{eq:SjW}
S_j'=\mathcal S(W_j),\qquad S_j=\mathcal S(A_j+B_jt),
\end{equation}
and both series converge absolutely.

\subsection{Proofs of Theorems~\ref{thm:four}--\ref{thm:structure}}
\begin{proof}[Proof of Theorems~\ref{thm:all} and~\ref{thm:unprimed}]
Let $4\le j\le18$. By Proposition~\ref{prop:real-rows} the hypotheses (R1), (R2) of Proposition~\ref{prop:real} hold with $(p,\ell)=(p_j,\ell_j)$, and part (d) applies to $W_j$ and to $A_j+B_jt$. With \eqref{eq:SjW} this gives $\pi S_j'=k_j'\,\Xi_j$ and $\pi S_j=k_j\,\Xi_j$, where $\Xi_j>0$ is the square root occurring in Proposition~\ref{prop:real}(d). By Proposition~\ref{prop:real-rows}(iii) the squares of these two numbers are $C_j'^2$ and $C_j^2$, and their signs are those of $k_j'<0$ and $k_j>0$; since $C_j'<0<C_j$, we obtain $S_j'=C_j'/\pi$ and $S_j=C_j/\pi$. For $j\in\{1,2,3,21\}$ the same argument applies with Propositions~\ref{prop:unit}, \ref{prop:unit9} and~\ref{prop:unit-rows}: $\pi^2\mathcal S(W)^2$ is the product of $k^2/(XY)$ and the square of the positive root in Proposition~\ref{prop:unit}(d), and the sign of $\mathcal S(W)$ is that of $\Rea k$. For $j\in\{19,20\}$ the two values are given directly by Propositions~\ref{prop:neg}(d) and~\ref{prop:neg-rows}. In all cases $S_j'=\rho_jS_j$ with $\rho_j=C_j'/C_j$, the rational number of Table~\ref{tab:unprimed}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:four}]
The four series are $S_1'$, $S_4'$, $S_{19}'$ and $S_{20}'$. Their evaluations are written out in Remarks~\ref{ex:IV1} and~\ref{ex:IV4} and in Table~\ref{tab:neg}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:structure}]
(i) The inequalities $0<Y_j<X_j<1$ hold in case (R). The two relations are Proposition~\ref{prop:real}(a), whose hypotheses hold by Proposition~\ref{prop:real-rows}; note that $\tau(\alpha_j)\tau(\beta_j)=p_j\tau(\beta_j)^2=\ell_j/2$. The description of the involution is Lemma~\ref{lem:landen-inv} together with Proposition~\ref{prop:real-rows}(i); the formula for $s_j$ in \eqref{eq:iota} is $\frac12(\kappa_j+1)u_j=16b_j^2/m_j$. (ii) is Lemma~\ref{lem:continuation}(U), Lemma~\ref{lem:transf}(D) and part (a) of Propositions~\ref{prop:unit} and~\ref{prop:unit9}, with Proposition~\ref{prop:unit-rows}; here $\tau(\ah_j)\tau(\bh_j)=p_j\tau(\bh_j)^2=n_j$. (iii) is Proposition~\ref{prop:neg}(a) with Proposition~\ref{prop:neg-rows}.
\end{proof}

\subsection{Null cubics}
At each point the primed and the unprimed weight are proportional modulo a cubic whose sum vanishes.
\begin{corollary}\label{cor:nulls}
For $1\le j\le21$ let $N_j\in\Z[t]$ and $\epsilon_j\in\Q$ be the primitive cubic and the scalar of Table~\ref{tab:nulls} in Appendix~\ref{app:nulls}. Then
\begin{equation}\label{eq:Njdefinition}
W_j(t)=\epsilon_jN_j(t)+\rho_j\,(A_j+B_jt),\qquad \sum_{n\ge0}N_j(n)\,\binom{2n}n^2\frac{T_{2n}(b_j,c_j)}{m_j^n}=0 .
\end{equation}
For the four series of Theorem~\ref{thm:four},
\begin{equation}\label{eq:fourN}
\begin{aligned}
N_1(t)&=371800t^3+536772t^2+262898t+47475,\\
N_4(t)&=-2688t^3+2424t^2+677t+82,\\
N_{19}(t)&=-25432t^3+37596t^2+2998t-567,\\
N_{20}(t)&=-642200t^3+6827932t^2-6352602t-1794663.
\end{aligned}
\end{equation}
\end{corollary}
\begin{proof}
The first identity in \eqref{eq:Njdefinition} is an identity between cubic polynomials with rational coefficients; it defines $\epsilon_jN_j$ and is how Table~\ref{tab:nulls} was computed. By \eqref{eq:SjW} and Theorems~\ref{thm:all} and~\ref{thm:unprimed}, $\epsilon_j\mathcal S(N_j)=S_j'-\rho_jS_j=0$, and $\epsilon_j\ne0$.
\end{proof}

\subsection{Universal identities and finite truncations}
The differential equation $\LL_FF=0$ yields, at an arbitrary point, polynomial weights of degree at least four with vanishing sum, and a closed form for the corresponding truncated sums. Let $z_0\ne0$, $u_0=16\delta z_0$, and with the polynomials \eqref{eq:PF} put
\begin{equation}\label{eq:Qk}
Q_k(t)=\sum_{i=0}^3u_0^i\,(t+i)^kP_i(t),\qquad k\ge0 .
\end{equation}
\begin{proposition}\label{prop:null}
Assume \eqref{eq:convergence}. Then $\sum_{n\ge0}Q_k(n)f_nz_0^n=0$ for all $k\ge0$. If $(1-u_0)\Dl(u_0)\ne0$, then $Q_k$ has degree $k+4$ and leading coefficient $(1-u_0)\Dl(u_0)$.
\end{proposition}
\begin{proof}
Since $\theta^ku^iP_i(\theta)=u^i(\theta+i)^kP_i(\theta)$, the identity $\theta^k\LL_FF=0$ reads $\sum_{i=0}^3\sum_{n\ge0}(n+i)^kP_i(n)\varphi_nu^{n+i}=0$ in the notation \eqref{eq:phi}. At $u=u_0$ the series converge absolutely, and $\varphi_nu_0^n=f_nz_0^n$. The coefficient of $t^{k+4}$ in $Q_k$ is $\sum_iu_0^i$ times the leading coefficient of $P_i$, which is $(1-u_0)\Dl(u_0)$ by Lemma~\ref{lem:factor}.
\end{proof}
\begin{proposition}\label{prop:boundary}
For every $N\ge1$ and $k\ge0$, with $f_n=0$ for $n<0$,
\begin{equation}\label{eq:boundary}
\sum_{n=0}^{N-1}Q_k(n)f_nz_0^n
=\sum_{j=0}^2(N+j)^k\,z_0^{N+j}\sum_{i=j+1}^3(16\delta)^iP_i(N+j-i)\,f_{N+j-i}.
\end{equation}
This is a finite identity and requires no assumption of convergence.
\end{proposition}
\begin{proof}
Apply $\theta^k\LL_F$ to the polynomial $F_N=\sum_{n<N}\varphi_nu^n$. The coefficient of $u^M$ in $\theta^k\LL_FF_N$ is $M^k\sum_iP_i(M-i)\varphi_{M-i}$, where $i$ runs over the indices with $0\le i\le3$ and $M-i<N$. For $M<N$ all four indices occur and the sum vanishes, being the coefficient of $u^M$ in $\LL_FF=0$. For $M=N+j$ with $0\le j\le2$ the indices are $i>j$, and for $M\ge N+3$ there are none. Hence $\theta^k\LL_FF_N=\sum_{j=0}^2(N+j)^ku^{N+j}\sum_{i>j}P_i(N+j-i)\varphi_{N+j-i}$. On the other hand, as in the proof of Proposition~\ref{prop:null}, the value of $\theta^k\LL_FF_N$ at $u_0$ is $\sum_{n<N}Q_k(n)\varphi_nu_0^n$. Finally $\varphi_nu_0^n=f_nz_0^n$ and $u_0^{N+j}\varphi_{N+j-i}=(16\delta)^iz_0^{N+j}f_{N+j-i}$.
\end{proof}
\begin{corollary}\label{cor:moments}
At each of the twenty-one points every moment $M_r=\sum_{n\ge0}n^rf_nz_0^n$, $r\ge0$, is a linear combination of $M_0$, $M_1$, $M_2$ with rational coefficients, and $A_jM_0+B_jM_1=C_j/\pi$.
\end{corollary}
\begin{proof}
The cubic $N_j$ has a nonzero leading coefficient, so \eqref{eq:Njdefinition} expresses $M_3$. For $r\ge4$ the polynomial $Q_{r-4}$ has degree $r$ by Proposition~\ref{prop:null}, since $(1-u_j)\Dl(u_j)\ne0$, and its vanishing sum expresses $M_r$ through the moments of lower order.
\end{proof}
Adding rational multiples of the polynomials $N_j$ and $Q_k$ to a weight changes the representation of a value and produces no new evaluation.

\section{Code and reproducibility}\label{scode}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{01\_Sun\_type\_IV}. It contains two sets of programs which share no code.

\subsection{The direct certificate}
The program \texttt{direct\_values.py}, with its data file \texttt{points.json}, proves the statements delegated to it in Propositions~\ref{prop:Phi}, \ref{prop:real-rows}, \ref{prop:unit-rows} and~\ref{prop:neg-rows}. It requires Python with SymPy and python-flint and is started by \texttt{python3 direct\_values.py}; a run takes about one minute and ends with the line reporting that all forty-two evaluations are certified. It performs the following steps.
\begin{center}\small
\begin{tabular}{@{}l p{112mm}@{}}\toprule
Step & Content\\\midrule
weights & Builds $G$ from \eqref{eq:Grow}, checks $\det G=9u^2/(16\Dl^2)$, inverts it and forms the twenty-one cubic weights $W_j$ of Corollary~\ref{cor:cubic}.\\[2pt]
tensor & Builds the matrix $C$ from \eqref{eq:vectorfield}--\eqref{eq:Crows} as rational functions of $X$, $Y$.\\[2pt]
modular & Forms the six polynomials of Proposition~\ref{prop:Phi}, checks their degrees and leading coefficients, and verifies that $\Phi_p(\lambda(p\tau),\lambda(\tau))$ vanishes through order $2(p+1)^2$ with the integer series \eqref{eq:lambda}; for $p=5$ the same test selects the factor.\\[2pt]
real rows & For $4\le j\le18$: the point of Table~\ref{tab:points} is the point of case (R); (R1) at a simple root; the partner relations $X_{j'}=X_j$, $Y_{j'}=(1-Y_j)/(1+Y_j)$; the hypothesis of Proposition~\ref{prop:real}(d) for both weights; the squares and signs of Proposition~\ref{prop:real-rows}(iii).\\[2pt]
$c<0$ & For $j=19,20$: the point, the relation $X^2(1-Y^2)=1$, (N1), $a'=1$, and the hypothesis of Proposition~\ref{prop:neg}(d) with $k=C_j'$ and $k=C_j$.\\[2pt]
unit circle & For $j=1,2,3,21$: the data of Table~\ref{tab:unit}, the values of $u$ and $\kappa$ recovered from $(X,Y)$ by \eqref{eq:XY}, the descended moduli, (U1), (U2) or (U2$'$), the equality $c'=1$, and the statements of Proposition~\ref{prop:unit-rows}(iv).\\\bottomrule
\end{tabular}
\end{center}
All numbers are elements of $\Q(\sqrt{p_1},\dots,\sqrt{p_r})$ for distinct primes $p_i$, of a quadratic extension $\Q(\sqrt{p_1},\sqrt{p_2},\omega)$, or of its extension by $\ii$, represented exactly; equalities are decided by normal forms, and signs by rational enclosures of the square roots whose precision is doubled until the sign is determined. No floating-point number is used. The output file \texttt{direct\_values\_output.json} lists, for every row and both series, the rational number $\pi^2S^2$ and the sign.

\subsection{The original certificates}
The directory \texttt{certificates} contains the programs with which the results were first obtained; the command \texttt{python3 certificates/verify\_all.py} runs them. They derive the operators of Section~\ref{s:ops} from \eqref{eq:even}, verify \eqref{eq:main-gauge}, the four column identities of Proposition~\ref{prop:tensor} and \eqref{eq:detC}, and compute the cubic reductions. For the special values they follow different routes from the one presented above: the points with real moduli are treated with the classical radical forms of the modular equations, the relevant real branches being isolated by Sturm sequences after elimination of the radicals; the row $j=1$ uses a cubic transformation with complex moduli; and the row $j=21$ uses a real descent together with a numerical determination of one sign by a truncated series with an explicit tail bound. These programs establish the primed values of the rows $1$, $4$, $19$, $20$ and $21$ and, for the other sixteen rows, the null relation of Corollary~\ref{cor:nulls}, that is $S_j'=\rho_jS_j$. They are independent of \texttt{direct\_values.py}, which in addition evaluates the unprimed series.

\subsection{What the programs establish}
A successful run verifies finitely many identities and inequalities between explicitly given algebraic numbers and polynomials. It does not replace the analytic arguments: the convergence of the series, the analytic continuation of \eqref{eq:WZ} in Lemma~\ref{lem:continuation}, the identification of the modular branches in Lemma~\ref{lem:simpleroot} and the use of Legendre's relation in Lemma~\ref{lem:complement} are proved in the text, and the theorem of Wan and Zudilin \eqref{eq:WZraw} is quoted from \cite{WZ}.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the rational differential transfer between the two generating functions, the evaluations of the twenty-one primed series and their certificates. The audit carried out by S.P.M. added the direct proofs of the twenty-one unprimed values, the uniform treatment of the branches of the modular correspondences, and the comparison with the earlier literature.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The programs of the folder \texttt{certificates} are those with which V.M. verified the transfer and the primed evaluations; the program \texttt{direct\_values.py} was written during the audit and shares no code with them. Both sets work in exact arithmetic in the number fields of the points and were run on all twenty-one rows; in addition every series was compared numerically with its closed form. The authors are responsible for the content.

\appendix
\section{The algebraic points}\label{app:points}
Table~\ref{tab:points} lists the points $(X_j,Y_j)$ for $4\le j\le18$. Each entry is an element of $\Q(\sqrt2,\sqrt{p'},\sqrt{q'})$, where $p'<q'$ are the two odd primes of the row, or of $\Q(\sqrt2,\sqrt3)$ for $j=4$, and is given by its coordinates on the basis indicated in the head of the table. Partner rows share the coordinate $X$. The points of the remaining six rows are given in Tables~\ref{tab:unit} and~\ref{tab:neg}.
\begin{center}\scriptsize
\makeatletter\def\@captype{table}\makeatother
\caption{The points $(X_j,Y_j)$, $4\le j\le18$, on the basis $1,\sqrt2,\sqrt{p'},\sqrt{q'},\sqrt{2p'},\sqrt{2q'},\sqrt{p'q'},\sqrt{2p'q'}$; for $j=4$ the basis is $1,\sqrt2,\sqrt3,\sqrt6$.}\label{tab:points}
\smallskip
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
 & $1$ & $\sqrt2$ & $\sqrt{p'}$ & $\sqrt{q'}$ & $\sqrt{2p'}$ & $\sqrt{2q'}$ & $\sqrt{p'q'}$ & $\sqrt{2p'q'}$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{3\}$}\\
$X_{4}$ & $-49$ & $35$ & $-28$ & $20$ & & & &\\
$Y_{4}$ & $-1$ & $1$ & $0$ & $0$ & & & &\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{3,5\}$}\\
$X_{5}=X_{7}$ & $-171$ & $-120$ & $98$ & $76$ & $70$ & $54$ & $-44$ & $-31$\\
$Y_{5}$ & $-171$ & $120$ & $-98$ & $76$ & $70$ & $-54$ & $44$ & $-31$\\
$Y_{7}$ & $-171$ & $120$ & $-98$ & $-76$ & $70$ & $54$ & $-44$ & $31$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{3,17\}$}\\
$X_{6}=X_{15}$ & $-242451$ & $171430$ & $139972$ & $-58800$ & $-98980$ & $41580$ & $33950$ & $-24005$\\
$Y_{6}$ & $-242451$ & $-171430$ & $-139972$ & $58800$ & $-98980$ & $41580$ & $33950$ & $24005$\\
$Y_{15}$ & $-242451$ & $171430$ & $-139972$ & $58800$ & $98980$ & $-41580$ & $33950$ & $-24005$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{3,7\}$}\\
$X_{8}=X_{9}$ & $-825$ & $-582$ & $-476$ & $312$ & $-336$ & $220$ & $180$ & $127$\\
$Y_{8}$ & $-825$ & $582$ & $-476$ & $312$ & $336$ & $-220$ & $180$ & $-127$\\
$Y_{9}$ & $-825$ & $-582$ & $476$ & $312$ & $336$ & $220$ & $-180$ & $-127$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{5,7\}$}\\
$X_{10}=X_{11}$ & $-15939$ & $11270$ & $7128$ & $-6024$ & $-5040$ & $4260$ & $2694$ & $-1905$\\
$Y_{10}$ & $-15939$ & $11270$ & $-7128$ & $-6024$ & $5040$ & $4260$ & $-2694$ & $1905$\\
$Y_{11}$ & $-15939$ & $-11270$ & $7128$ & $6024$ & $5040$ & $4260$ & $-2694$ & $-1905$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{3,13\}$}\\
$X_{12}=X_{14}$ & $-33099$ & $-23400$ & $19110$ & $9180$ & $13510$ & $6490$ & $-5300$ & $-3747$\\
$Y_{12}$ & $-33099$ & $23400$ & $19110$ & $9180$ & $-13510$ & $-6490$ & $-5300$ & $3747$\\
$Y_{14}$ & $-33099$ & $23400$ & $19110$ & $-9180$ & $-13510$ & $6490$ & $5300$ & $-3747$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{5,13\}$}\\
$X_{13}=X_{16}$ & $-1874961$ & $1325796$ & $838508$ & $520020$ & $-592914$ & $-367710$ & $-232560$ & $164445$\\
$Y_{13}$ & $-1874961$ & $-1325796$ & $838508$ & $-520020$ & $592914$ & $-367710$ & $232560$ & $164445$\\
$Y_{16}$ & $-1874961$ & $-1325796$ & $-838508$ & $520020$ & $-592914$ & $367710$ & $232560$ & $164445$\\
\midrule\multicolumn{9}{@{}l}{odd primes $\{5,19\}$}\\
$X_{17}=X_{18}$ & $-79097931$ & $-55930680$ & $35373668$ & $18146310$ & $25012962$ & $12831378$ & $-8115276$ & $-5738367$\\
$Y_{17}$ & $-79097931$ & $55930680$ & $-35373668$ & $18146310$ & $25012962$ & $-12831378$ & $8115276$ & $-5738367$\\
$Y_{18}$ & $-79097931$ & $55930680$ & $35373668$ & $18146310$ & $-25012962$ & $-12831378$ & $-8115276$ & $5738367$\\
\bottomrule
\end{tabular}
\end{center}

\section{The null cubics}\label{app:nulls}
Table~\ref{tab:nulls} lists the cubics of Corollary~\ref{cor:nulls}, written $N_j(t)=\nu_3t^3+\nu_2t^2+\nu_1t+\nu_0$, and the scalars $\epsilon_j$. With $\rho_j$, $A_j$, $B_j$ from Table~\ref{tab:unprimed} they determine the cubic weights: $W_j=\epsilon_jN_j+\rho_j(A_j+B_jt)$.
\begin{center}\scriptsize
\makeatletter\def\@captype{table}\makeatother
\caption{The null cubics $N_j$ and the scalars $\epsilon_j$.}\label{tab:nulls}
\smallskip
\begin{tabular}{@{}rlrrrr@{}}\toprule
$j$ & $\epsilon_j$ & $\nu_3$ & $\nu_2$ & $\nu_1$ & $\nu_0$\\\midrule
1 & $1/216$ & $371800$ & $536772$ & $262898$ & $47475$\\
2 & $1/576$ & $508640$ & $598992$ & $258514$ & $49389$\\
3 & $1/3888$ & $86874080$ & $19269888$ & $6824206$ & $1178691$\\
4 & $1/9$ & $-2688$ & $2424$ & $677$ & $82$\\
5 & $1/54$ & $-17920$ & $44304$ & $3418$ & $-507$\\
6 & $1/105$ & $-78400627200$ & $144040392$ & $51988179$ & $7995166$\\
7 & $1/12$ & $-40320$ & $9432$ & $3189$ & $466$\\
8 & $1/12$ & $-919296$ & $74808$ & $26409$ & $3994$\\
9 & $1/36$ & $-68096$ & $325368$ & $-61111$ & $-24696$\\
10 & $1/48$ & $-1097600$ & $1889048$ & $273637$ & $17550$\\
11 & $3/2450$ & $-2488320$ & $925776$ & $274722$ & $42377$\\
12 & $1/15$ & $-1462406400$ & $10134792$ & $3652779$ & $561166$\\
13 & $1/97200$ & $-87870056960$ & $4887371568$ & $1602995846$ & $264502911$\\
14 & $1/6480$ & $-18054400$ & $331220016$ & $-563908826$ & $-149947209$\\
15 & $1/7560$ & $-256211200$ & $9315803184$ & $-34518423242$ & $-8876036973$\\
16 & $3/67184$ & $-57647116800$ & $341803288944$ & $-111193230642$ & $-36441859757$\\
17 & $9/98192$ & $-1287329621760$ & $16050862224$ & $5331119538$ & $886562893$\\
18 & $1/1987011$ & $-6944538863360$ & $93513021733848$ & $-108740548810519$ & $-29511025654086$\\
19 & $1/36$ & $-25432$ & $37596$ & $2998$ & $-567$\\
20 & $1/240$ & $-642200$ & $6827932$ & $-6352602$ & $-1794663$\\
21 & $12/215$ & $3047851800$ & $1268507034$ & $451578921$ & $83177500$\\
\bottomrule
\end{tabular}
\end{center}

\end{document}